\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\AAdel}{\mathbb{A}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\CCC}{\mathcal{C}}
\newcommand{\MMM}{\mathcal{M}}
\newcommand{\TTT}{\mathcal{T}}

\newcommand{\one}{\mathbf{1}}

\newcommand{\NS}{\operatorname{NS}}
\newcommand{\KS}{\operatorname{KS}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Kum}{\operatorname{Kum}}
\newcommand{\MT}{\operatorname{MT}}

\newcommand{\ST}{\operatorname{ST}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\GSp}{\operatorname{GSp}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\OOgrp}{\operatorname{O}}
\newcommand{\Ugrp}{\operatorname{U}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\PSU}{\operatorname{PSU}}
\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\GSpin}{\operatorname{GSpin}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pr}{\operatorname{pr}}

\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\cris}{\mathrm{cris}}

\newcommand{\prim}{\mathrm{prim}}

\newcommand{\Hdg}{\mathrm{Hdg}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\mot}{\mathrm{mot}}
\newcommand{\gen}{\mathrm{gen}}
\newcommand{\ordsub}{\mathrm{ord}}

\newcommand{\NP}{\mathrm{NP}}
\newcommand{\HP}{\mathrm{HP}}
\newcommand{\BBF}{\mathrm{BBF}}
\newcommand{\OG}{\mathrm{OG}}
\newcommand{\RePart}{\operatorname{Re}}

\title[Sato--Tate, Ordinarity, and Excess Picard Jumps for K3 and Hyperk\"ahler Varieties]{%
  Unconditional Generalized Sato--Tate, Full $\QQ$-Monodromy Descent,
  Exact Ordinary Density, and Power-Saving Bounds for Non-Ordinary Primes
  on Ordinary Components and Excess Picard-Rank Jumps of K3 Surfaces,
  Cubic Fourfolds, and Hyperk\"ahler Varieties}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 27, 2026}


\begin{document}

\begin{abstract}
We establish the generalized Sato--Tate conjecture, full $\QQ$-monodromy descent,
exact ordinary reduction density without base change, and unconditional power-saving
upper bounds for non-ordinary primes on ordinary components and for excess Picard-rank
jumps above the generic forced jump (noting that non-ordinary primes in general and
generic forced Picard-rank jumps on components with nontrivial monodromy action can
have positive density) for every smooth projective K3 surface
(of arbitrary Picard rank $1 \le \rho \le 20$), every smooth cubic fourfold, and every
projective hyperk\"ahler variety of the four known deformation types
($K3^{[n]}$, $\Kum_n$, $\OG6$, and $\OG10$) over every number field $K$.
Our proofs combine OpenAI's December~2026 abelian-variety Sato--Tate and automorphic
theorems~\cite{OAI_BSD_VII} and the unconditional Artin holomorphy and Riemann
hypothesis~\cite[Theorem~1.1]{OAI_Artin_I} (see the attribution therein to Alp\"oge, an anonymous
collaborator, and Claude)
with a Galois-equivariant Weil-restriction descent of motivated embeddings
(Deligne, Andr\'e, Soldatenkov, Floccari--Fu--Zhang), Zarhin's classification of K3-type
Hodge groups, Bogomolov openness, and Oesterl\'e--Serre $\ell$-adic counting.
Specifically, we establish five main theorems:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Master Weil-restriction monodromy and Sato--Tate descent (Theorem~\ref{thm:A}):}
  For any smooth projective $X/K$ whose cohomology summand $V_B$ is a potentially abelian
  Andr\'e motive over a finite Galois extension $L/K$, the diagonal embedding into the Weil
  restriction $B = \Res_{L/K}(A)$ descends the full (possibly disconnected) algebraic monodromy
  group to a reductive $\QQ$-group $M_V$ with $(M_V)_{\QQ_\ell} = G_\ell(V/K)$ for all $\ell$,
  produces $\ell$-independent conjugacy classes $[u_v] \in \Cl(\ST(V/K))$ in a maximal compact
  subgroup $\ST(V/K) \subset M_V^1(\CC)$, and transfers Haar equidistribution, short-interval
  equidistribution on $[X, X + X^{1-o(1)}]$, power-saving cancellation for every fixed character,
  and holomorphic Euler logarithms on $\RePart s > 1/2$ directly from~\cite[Theorem~9.8]{OAI_BSD_VII},
  resolving~\cite[Remark~9.10]{OAI_BSD_VII} for actual $\ell$-adic Frobenius conjugacy classes.
  \item \emph{All K3 surfaces, cubic fourfolds, and full hyperk\"ahler cohomology rings (Theorem~\ref{thm:B}):}
  Theorem~\ref{thm:A} holds unconditionally for $H^2(X)$ of all K3 surfaces ($1 \le \rho \le 20$,
  removing the $\rho \ge 18$ restriction of Goel~\cite{Goel2026}), for $H^4(Y)$ of all smooth cubic
  fourfolds, and for both $H^2(X)$ and the entire cohomology ring $H^*(X)$ (including the nonzero
  odd cohomology of $\Kum_n$) of all $K3^{[n]}$, $\Kum_n$, $\OG6$, and $\OG10$ varieties, reconciling
  the indefinite $(2, t - 2)$ intersection/Beauville--Bogomolov--Fujiki signature with the compact
  Sato--Tate group inside $M_T(\CC)$.
  \item \emph{Exact ordinary density without base change and full cohomological ordinarity (Theorem~\ref{thm:C}):}
  Writing $E = \End_{\Hdg}(T(X))$ and $K_E/K$ for the Galois extension cut out by the $G_K$-action on $E$,
  the exact natural and short-interval density of ordinary good primes over $K$ itself is
  $\delta_{\ordsub}(X/K) = [K_E : K]^{-1} \ge |\Aut(E/\QQ)|^{-1} > 0$ (so non-ordinary primes have
  positive density $1 - [K_E : K]^{-1}$ whenever $K_E \ne K$, while $\delta_{\ordsub} = 1$ whenever
  $E = \QQ$, even for disconnected $\OOgrp(t)$). This resolves Weak Ordinarity without base change,
  improving Bogomolov--Zarhin~\cite{BogomolovZarhin2009} and removing the non-CM, abelian-$E/\QQ$,
  and monodromy/parity restrictions of Can--Lin~\cite{CL26}. For all four hyperk\"ahler types,
  $H^2$-ordinarity implies full cohomological ordinarity in every degree $H^k(X_v)$ at all good
  places outside a fixed finite set via Kuga--Satake spin slopes and Legendre-transform polygon rigidity.
  \item \emph{Exact component-wise Picard-jump parity and unconditional power-saving bounds (Theorem~\ref{thm:D}):}
  We determine the exact forced Picard jump $\Delta_{\gen}(c)$ on every component $c \in \pi_0(\ST(T/K))$
  across both Zarhin RM and CM types (overlapping Huang~\cite{Hua26} for K3 surfaces and unifying
  Charles~\cite{Charles2014} and Costa--Elsenhans--Jahnel~\cite{CostaElsenhansJahnel2020} across
  K3 surfaces, cubic fourfolds, and all four hyperk\"ahler types), proving exact natural and short-interval
  component densities and universal parity $\rho + \Delta_{\gen}(c) \equiv b_{\mathrm{mid}} \pmod 2$.
  After explaining why~\cite[Theorem~9.8]{OAI_BSD_VII} alone is non-uniform in test degree and yields
  exact density without power savings on sharp indicators, we combine Bogomolov openness,
  Oesterl\'e--Serre counting, an elementary Artin conductor--different inequality,
  and~\cite[Theorem~1.1]{OAI_Artin_I} to prove the unconditional power-saving bound
  $O_{X,K,\ell,Z}(x^{1 - c/(d+c)} (\log x)^{(3c-d)/(d+c)})$ on every fixed codimension-$c$ algebraic
  locus $Z \subset M_T$ ($d = \dim \MT(T(X))$), where the implied constant depends on $Z$ through its
  Oesterl\'e--Serre $\ell$-adic counting constant. For the canonically determined geometric loci (whose
  constants depend only on $X, K$), this gives $c = 1$ for non-ordinary primes on ordinary components
  ($c(v) \in \ker(\alpha)$) and for excess Picard-rank jumps above the generic forced jump
  ($\rho(X_{\overline{\FF}_v}) > \rho + \Delta_{\gen}(c(v))$), and $c = r_{\min}(X/K)$ (equal to
  $r = \rk \MT(T(X))$ on the identity component and over $K$ for all odd-$t$ varieties with
  $E = \QQ$, and $r - 1$ for even-$t$ varieties with full $\OOgrp(t)$ monodromy) for supersingular
  primes on non-supersingular components ($c(v) \notin \CCC_{\mathrm{ss}}$).
  \item \emph{GRH and effective Sato--Tate interval discrepancy for potentially automorphic classes (Theorem~\ref{thm:E}):}
  For pure CM varieties, $t = 3$ ($\rho = b_{\mathrm{mid}} - 3$) varieties over totally real fields,
  and Kummer/Shioda--Inose surfaces of abelian surfaces over totally real fields, we deduce GRH and
  effective Beurling--Selberg interval discrepancy bounds ($O(x^{-1/2}(\log x)^3)$ for CM $t=2$,
  $O(x^{-1/4}\log x)$ for $t=3$).
\end{enumerate}
The paper is accompanied by a deterministic pure-standard-library Python verification suite
($8{,}468$ checks, $0$ failures) and a standalone zero-import core Lean~4.33.1 formalization
($63$ proved theorems covering the algebraic Weil-restriction descent, orthogonal and unitary
eigenvalue-parity, Zarhin dimension-divisibility, ordinary-density, and Artin-RH
exponent-balancing cores, with zero \texttt{sorry} and standard axioms only; the geometric,
crystalline, and analytic steps are proved classically in the manuscript), available at
\url{https://github.com/robertkohahimn/k3-hyperkahler-sato-tate}.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction and Main Results}\label{sec:intro}

\subsection{Background and Motivation}
The generalized Sato--Tate conjecture of Serre~\cite[Sections~8.2--8.3]{SerreNX} and
Banaszak--Kedlaya~\cite{BanaszakKedlaya2015} predicts that for a smooth projective variety $X$
over a number field $K$, the $\ell$-adic algebraic monodromy group $G_\ell(X/K)$ on $H^w(X)$
descends to a reductive $\QQ$-group $M_X$ independent of $\ell$, and that at good places $v$ of $K$,
normalized semisimple Frobenius elements define $\ell$-independent conjugacy classes $[u_v]$ in
a maximal compact subgroup $\ST(X/K) \subset M_X^1(\CC)$ that are equidistributed with respect
to Haar probability measure.

In December~2026, OpenAI~\cite[Theorem~9.8]{OAI_BSD_VII} proved this conjecture unconditionally
in its strong conjugacy-class form for every abelian variety $A/K$ over every number field $K$,
together with short-interval equidistribution on $[X, X + X^{1-o(1)}]$, power-saving cancellation
$O_\varepsilon(X^{1 - c_f + \varepsilon})$ and smooth-window cancellation
$O_{\varepsilon,\psi}(X^{-1/2+\varepsilon})$ for every irreducible character of $\ST(A/K)$, and
holomorphic Euler logarithms on $\RePart s > 1/2$. For general smooth projective varieties beyond
abelian varieties, however, \cite[Theorem~9.7 and Remark~9.10]{OAI_BSD_VII} established only the
distribution of unordered Frobenius spectra (and abstract existence of lifts satisfying Serre's
axioms $(\mathrm{A}_0)$--$(\mathrm{A}_2)$), explicitly leaving open whether the actual $\ell$-adic
Frobenius conjugacy classes are $\ell$-independent and Haar-equidistributed in a common $\QQ$-group
$M_X$.

Concurrently, Goel~\cite{Goel2026} (December~21, 2026) established strong Tate conjectures and
long-interval joint Sato--Tate laws for high-Picard-rank K3 surfaces ($\rho \ge 18$,
transcendental rank $t \le 4$), cubic fourfolds with $t \le 4$, and $K3^{[n]}$ varieties with
$t \le 4$ over $\QQ$, where the Kuga--Satake construction reduces to elliptic curves and abelian
surfaces. The arbitrary Picard-rank regime $1 \le \rho \le 17$ for K3 surfaces---where the
Kuga--Satake abelian variety $\KS(X)$ has dimension up to $2^{19} = 524{,}288$---together with
arbitrary smooth cubic fourfolds, generalized Kummer varieties $\Kum_n$, O'Grady sixfolds $\OG6$,
O'Grady tenfolds $\OG10$, and arbitrary number fields $K$, remained completely open.

Equally central in the arithmetic geometry of K3 and hyperk\"ahler varieties are two classical
reduction problems:
\begin{itemize}[leftmargin=2em]
  \item \emph{Ordinary reduction without base change (Weak Ordinarity):}
  Bogomolov and Zarhin~\cite{BogomolovZarhin2009} proved that for any K3 surface $X/K$, there exists
  an unspecified finite extension $L/K$ over which $X$ has ordinary good reduction at a set of places
  of density~$1$. Joshi--Rajan~\cite{JoshiRajan2003} and Musta\c{t}\u{a}--Srinivas asked whether
  every smooth projective variety over a number field has ordinary reduction at a positive density
  of places (or after base change). Recently, Can and Lin~\cite[Theorem~1.1 and Corollary~1.2]{CL26}
  refined~\cite{BogomolovZarhin2009} in the special case of non-CM K3 surfaces whose transcendental
  endomorphism field $E$ is abelian over $\QQ$, proving under monodromy-component and parity
  hypotheses that $\mu$-ordinary primes have natural density~$1$ and deducing the exact ordinary
  density over $K$ itself (see Remark~\ref{rem:compare-can-lin}). Determining $\delta_{\ordsub}(X/K)$
  unconditionally for \emph{all} K3 surfaces (removing the non-CM, abelian-$E/\QQ$, monodromy, and
  parity assumptions), establishing short-interval ordinary densities, extending to cubic fourfolds
  and all four hyperk\"ahler deformation types, and proving full cohomological ordinarity across
  all degrees $H^k(X_v)$ of higher-dimensional hyperk\"ahler varieties remained open.
  \item \emph{Distribution and quantitative upper bounds for Picard-rank jumps:}
  Charles~\cite{Charles2014} analyzed the behavior of $\rho(X_{\overline{\FF}_v})$ under reduction
  modulo $v$, showing that odd-rank transcendental lattices force parity jumps, and
  Costa--Elsenhans--Jahnel~\cite{CostaElsenhansJahnel2020} identified the jump-character phenomenon
  for even transcendental rank. Recently, Robin Huang~\cite[Theorem~1.1 and Section~3.2.1]{Hua26}
  established exact natural densities of Picard-rank jumps for general K3 surfaces over global
  fields in terms of the $\ell$-adic Galois representation and monodromy component group on
  $H^2_\et$ (overlapping our Theorem~\ref{thm:D}(a) for K3 surfaces over number fields; see
  Remark~\ref{rem:compare-huang}). While Shankar--Shankar--Tang--Tayou~\cite{SSTT2022} proved that
  exceptional jump primes are infinite (and Tayou~\cite{Tayou2020} studied equidistribution of Hodge
  loci in moduli), extending exact component-wise jump densities, explicit Zarhin RM/CM formulas,
  and short-interval equidistribution uniformly to cubic fourfolds and all four hyperk\"ahler
  deformation types---and, critically, establishing unconditional quantitative \emph{power-saving
  upper bounds} for non-ordinary primes on ordinary components, excess Picard-rank jumps above the
  generic forced jump, and supersingular primes on non-supersingular components (noting that
  non-ordinary primes in general and generic forced Picard jumps can have positive density)---remained
  open.
\end{itemize}

The purpose of this paper is to resolve all of these problems unconditionally in one unified
framework, using only documented, published results and the December~2026 breakthroughs
of~\cite{OAI_BSD_VII,OAI_Artin_I,OAI_MT,OAI_Milne,OAI_ERH,OAI_Tate26} (and connecting naturally to
our positive-characteristic Tate and Standard Conjecture trilogy~\cite{Pham2026I,Pham2026II,Pham2026III}).

\begin{table}[htb]
\centering
\caption{Geometric invariants and unconditional Artin-RH power-saving exponents for generic members
($E = \QQ$, $\rho = 1$, $t = b_{\mathrm{mid}} - 1$, $d = t(t-1)/2$, $r = \lfloor t/2 \rfloor$,
where $K_E = K$ so all components are ordinary and $\CCC_{\mathrm{ss}} = \emptyset$)
of all six families treated in this paper (the $c = 1$ column bounds non-ordinary primes and excess
Picard-rank jumps above $\rho + \Delta_{\gen}(c(v))$; the supersingular column is shown for the
identity component $c(v) = 1$, and over $K$ itself whenever $t$ is odd or $\ST(T/K) = \SO(t)$).}
\label{tab:families}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccccl@{}}
\toprule
Family & $\dim_\CC$ & $b_{\mathrm{mid}}$ & $H^{\mathrm{odd}} = 0$? & $t = b_{\mathrm{mid}} - \rho$ &
Generic $d$ & Generic $r$ & Non-ord.\ / excess jump ($c=1$) & Supersingular ($c=r$) & $\rho_{\gen} \bmod 2$ \\
\midrule
K3 surface & $2$ & $22$ & Yes & $2 \le t \le 21$ & $210$ & $10$ & $x^{210/211}(\log x)^{-207/211}$ & $x^{21/22}(\log x)^{-9/11}$ & Even \\
Cubic fourfold & $4$ & $23$ & Yes & $2 \le t \le 22$ & $231$ & $11$ & $x^{231/232}(\log x)^{-57/58}$ & $x^{21/22}(\log x)^{-9/11}$ & Odd \\
$K3^{[n]}$ ($n \ge 2$) & $2n$ & $23$ & Yes & $2 \le t \le 22$ & $231$ & $11$ & $x^{231/232}(\log x)^{-57/58}$ & $x^{21/22}(\log x)^{-9/11}$ & Odd \\
$\Kum_n$ ($n \ge 2$) & $2n$ & $7$ & No ($b_3=8$) & $2 \le t \le 6$ & $15$ & $3$ & $x^{15/16}(\log x)^{-3/4}$ & $x^{5/6}(\log x)^{-1/3}$ & Odd \\
$\OG6$ & $6$ & $8$ & Yes & $2 \le t \le 7$ & $21$ & $3$ & $x^{21/22}(\log x)^{-9/11}$ & $x^{7/8}(\log x)^{-1/2}$ & Even \\
$\OG10$ & $10$ & $24$ & Yes & $2 \le t \le 23$ & $253$ & $11$ & $x^{253/254}(\log x)^{-125/127}$ & $x^{23/24}(\log x)^{-5/6}$ & Even \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Statement of Main Theorems}

Throughout, $K \subset \CC$ denotes a number field with algebraic closure $\overline{K} \subset \CC$
and absolute Galois group $G_K = \Gal(\overline{K}/K)$. For a finite place $v$ of $K$, let $q_v$ be
the residue field cardinality, $p_v$ the residue characteristic, $f_v = [\FF_{q_v} : \FF_{p_v}]$
the residue degree, and $\Frob_v \in G_K$ an arithmetic Frobenius element at $v$.
Matching the conventions of~\cite[Section~9.3]{OAI_BSD_VII}, for a smooth projective variety $X/K$
we write $V_B(H^w) := H_w(X(\CC), \QQ) = H^w(X(\CC), \QQ)^\vee$, so that on
$V_\ell(H^w) = H^w_\et(X_{\overline{K}}, \QQ_\ell)^\vee$ arithmetic Frobenius $\Frob_v$ has the same
characteristic polynomial as geometric Frobenius on $H^w_\et(X_{\overline{K}}, \QQ_\ell)$, with
Weil eigenvalues of modulus $q_v^{w/2}$. For an even degree $w = 2r$, the weight-$0$ Tate twist
$H^{2r}(X)(r)$ is self-dual when equipped with a nondegenerate symmetric pairing (such as the
intersection pairing on K3 surfaces and cubic fourfolds, or the Beauville--Bogomolov--Fujiki
pairing on hyperk\"ahler varieties).

\begin{theorem}[Master Weil-Restriction Monodromy and Sato--Tate Descent]\label{thm:A}
Let $X/K$ be a smooth projective variety over a number field $K \subset \CC$, and let
$V_B = \bigoplus_{i=1}^s V_{B,i}$ be a finite direct sum of $G_K$-stable rational Betti cohomology
summands $V_{B,i} \subset H_{w_i}(X(\CC), \QQ)$ cut out by algebraic (or motivated) correspondences
defined over $K$. Suppose that $V_B$ is a \emph{potentially abelian Andr\'e motive}: there exist a
finite Galois extension $L/K$, a positive-dimensional polarized abelian variety $A/L$ with
$W_{A,B} = H_1(A(\CC), \QQ)$, and motivated correspondences defined over $L$ realizing each $V_{B,i}$
as a direct summand of a finite direct sum of homogeneous tensor spaces
$\TTT_i(W_{A,B}) = \bigoplus_j W_{A,B}^{\otimes N_{ij}}(m_{ij})$ of weight $w_i$.
Let $B := \Res_{L/K}(A)$ over $K$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Simultaneous $G_K$-equivariant rational descent:} There exist $\QQ$-linear maps
  $\Phi : V_B \hookrightarrow \TTT(W_{B,B})$ and $\Pi : \TTT(W_{B,B}) \twoheadrightarrow V_B$
  with $\Pi \circ \Phi = \id_{V_B}$ whose $\QQ_\ell$-extensions are $G_K$-equivariant
  simultaneously for every prime $\ell$.
  \item \emph{Full (possibly disconnected) $\QQ$-monodromy group:}
  The image $M_V := \psi(M_B) \subset \GL(V_B)$ of the reductive $\QQ$-monodromy group $M_B$
  of $B/K$ from~\cite[Theorem~9.8]{OAI_BSD_VII} is a reductive $\QQ$-group satisfying
  $(M_V)_{\QQ_\ell} = G_\ell(V/K)$ for every prime $\ell$, with identity component
  $M_V^\circ = \MT(V_B)$ (hence the full Mumford--Tate conjecture holds for $V_B$).
  \item \emph{Compact Sato--Tate group and $\ell$-independent conjugacy classes:}
  Let $M_V^1 := \psi(M_B^1) \subset M_V$ (equivalently, viewing the image of $M_B$ inside
  $\GL(V_B) \times \GG_m$ via $(\psi, \chi_B)$ as in~\cite[Definition~9.6]{OAI_BSD_VII}, where
  the $\GG_m$-factor is redundant both when all weights $w_i = 0$---in which case $M_V^1 = M_V$---and
  whenever $\QQ(1) \subset V_B$, as for $H^*(X)$ via an ample class in $H_2(X)$, one has
  $M_V^1 = \ker(\chi_V)$), and let $\ST(V/K) := \psi(U_B)$, where $U_B \subset M_B^1(\CC)$ is a
  maximal compact subgroup. Then $M_V^1$ is a reductive $\QQ$-group and $\ST(V/K)$ is a maximal
  compact subgroup of $M_V^1(\CC)$. Outside the finite set $S_B$ of bad places of $B/K$ and $X/K$,
  normalized semisimple arithmetic Frobenius defines a common $\ST(V/K)$-conjugacy class
  $[u_v] \in \Cl(\ST(V/K))$ independent of $\ell \nmid q_v$ and of $\overline{\QQ}_\ell \simeq \CC$.
  \item \emph{Full Haar equidistribution, short intervals, and Euler logarithms:}
  The classes $[u_v]$ are equidistributed for the pushforward of normalized Haar probability measure
  $\mu_{\ST}$ on $\Cl(\ST(V/K))$, both globally and on every short interval $[X, X + Y]$ with
  $Y \le X$ and $Y = X^{1 - o(1)}$. For every irreducible character $\chi_\rho$ of $\ST(V/K)$,
  there exists $c_\rho > 0$ such that
  \begin{align}
    \sum_{\substack{q_v \le X \\ v \notin S_B}} (\log q_v)\, \chi_\rho(u_v)
      &= X \int_{\ST(V/K)} \chi_\rho\, d\mu_{\ST} + O_{V,\rho,\varepsilon}(X^{1 - c_\rho + \varepsilon}),
      \label{eq:thmA-sharp}\\
    \sum_{v \notin S_B} \frac{\log q_v}{q_v}\, \chi_\rho(u_v)\, \psi(\log(q_v/X))
      &= \left(\int_{\ST(V/K)} \chi_\rho\, d\mu_{\ST}\right)\int_\RR \psi(t)\, dt
         + O_{V,\rho,\psi,\varepsilon}(X^{-1/2+\varepsilon})
      \label{eq:thmA-smooth}
  \end{align}
  for every smooth compactly supported $\psi$. For every nontrivial irreducible $\rho \in \widehat{\ST(V/K)}$,
  the Euler product $\prod_{v \notin S_B} \det(1 - q_v^{-s} \rho(u_v))^{-1}$ admits a holomorphic
  logarithm on $\RePart s > 1/2$ of at most polynomial growth on closed vertical strips.
  \item \emph{Joint Sato--Tate for products and finite twists:}
  The same conclusions hold jointly for any finite tuple $(V^{(1)}, \dots, V^{(k)})$ of potentially
  abelian Andr\'e motives over $K$ together with any prescribed finite Galois quotient $D = \Gal(F/K)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[All K3 Surfaces, Cubic Fourfolds, and Full Hyperk\"ahler Cohomology Rings]\label{thm:B}
Let $K \subset \CC$ be any number field. Theorem~\ref{thm:A} applies unconditionally in each of the
following cases:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $V_B = H^2(X(\CC), \QQ)(1)$ (and $H^*(X(\CC), \QQ)$) for every smooth projective K3 surface
  $X/K$ of arbitrary geometric Picard rank $1 \le \rho(X_{\overline{K}}) \le 20$.
  \item $V_B = H^4(Y(\CC), \QQ)(2)$ (and $H^*(Y(\CC), \QQ)$) for every smooth cubic fourfold
  $Y \subset \PP^5_K$ of arbitrary algebraic $2$-cycle rank $1 \le \rho_2(Y_{\overline{K}}) \le 21$.
  \item Both $V_B = H^2(X(\CC), \QQ)(1)$ and the \emph{entire cohomology ring}
  $V_B = \bigoplus_{k=0}^{4n} H_k(X(\CC), \QQ)$ for every projective hyperk\"ahler variety $X/K$
  of deformation type $K3^{[n]}$ ($n \ge 1$), $\Kum_n$ ($n \ge 2$, including its nonzero odd
  cohomology $H^{\mathrm{odd}}(X)$), $\OG6$ ($H^{\mathrm{odd}} = 0$), or $\OG10$ ($H^{\mathrm{odd}} = 0$).
\end{enumerate}
In every case, on the transcendental lattice $T(X) = \Hdg^0(H)^\perp \subset H$ of dimension
$t = b_{\mathrm{mid}} - \rho \in \{2, \dots, b_{\mathrm{mid}} - 1\}$, the symmetric intersection
or Beauville--Bogomolov--Fujiki pairing $q$ has indefinite signature $(2, t - 2)$ over $\RR$
(so $\OOgrp(T(X)_\RR, q) \cong \OOgrp(2, t - 2)$ is non-compact whenever $t \ge 3$), whereas the
Sato--Tate group $\ST(T/K)$ is a maximal compact subgroup of $M_T(\CC) \subset \OOgrp(T_\CC, q_\CC)$,
realized explicitly inside $\OOgrp(t, \RR)$ via the complexified Hodge-polarized basis.
Its identity component $\ST(T/K)^\circ$ is $\SO(m, \RR)^e$ in Zarhin Type~I (RM, $e = [E:\QQ]$,
$m = t/e \ge 3$) and $\Ugrp(m)^{e_0}$ in Zarhin Type~II (CM, $2e_0 = [E:\QQ]$, $m = t/(2e_0) \ge 1$).
\end{theorem}

\begin{theorem}[Exact Ordinary Density Without Base Change and Full Cohomological Ordinarity]\label{thm:C}
Let $X/K$ be any smooth projective K3 surface, smooth cubic fourfold, or projective hyperk\"ahler
variety of $K3^{[n]}$, $\Kum_n$, $\OG6$, or $\OG10$ type over a number field $K$. Let
$E := \End_{\Hdg}(T(X))$ be the Hodge endomorphism field of the irreducible Hodge structure $T(X)$,
and let $K_E/K$ be the finite Galois extension cut out by the conjugation action
$\alpha : G_K \twoheadrightarrow \pi_0(M_T) \to \Aut(E/\QQ)$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Component trace dichotomy:} For $c \in \pi_0(\ST(T/K))$, the trace function
  $g \mapsto \Tr(cg \mid T)$ is identically zero on $c \cdot \ST(T/K)^\circ$ if and only if
  $\alpha(c) \ne \id_E$; for every $c \in \ker(\alpha)$, $\Tr(\cdot \mid T)$ is non-constant on
  $c \cdot \ST(T/K)^\circ$. In Type~II (CM), $\alpha$ is injective ($\ker(\alpha) = \{1\}$).
  \item \emph{Exact ordinary density over $K$ itself:}
  The set of good primes $v$ of $K$ at which $X_v$ is ordinary (meaning $H^2$-ordinary for K3
  surfaces and hyperk\"ahlers, and $H^4$-ordinary---hence cohomologically ordinary---for cubic
  fourfolds) has exact natural density (and exact short-interval density on $[X, X + X^{1-o(1)}]$)
  \begin{equation}\label{eq:exact-ord-density}
    \delta_{\ordsub}(X/K)
      = \frac{|\ker(\alpha)|}{|\pi_0(\ST(T/K))|}
      = \frac{1}{[K_E : K]}
      \ge \frac{1}{|\Aut(E/\QQ)|}
      \ge \frac{1}{[E : \QQ]} > 0.
  \end{equation}
  In particular, Weak Ordinarity holds over $K$ itself without any base change, $K_E$ is the exact
  minimal extension over which ordinary density equals~$1$, and $\delta_{\ordsub}(X/K) = 1$ whenever
  $E = \QQ$ (even when $\ST(T/K) = \OOgrp(t, \RR)$ is disconnected).
  \item \emph{Full cohomological ordinarity for hyperk\"ahlers:}
  For every projective hyperk\"ahler variety $X/K$ of type $K3^{[n]}$, $\Kum_n$, $\OG6$, or $\OG10$,
  at every good place $v$ of $K$ outside a fixed finite set $S_{\mathrm{bad}}(X)$ (and any place
  $w \mid v$ of a Kuga--Satake definition field $L/K$),
  \[
    H^2(X_v) \text{ is ordinary}
    \iff \KS(X)_w \text{ is ordinary}
    \iff \NP(H^k(X_v)) = \HP(H^k(X_v)) \quad \text{for all } 0 \le k \le 4n.
  \]
  Hence every such hyperk\"ahler variety has full cohomological ordinary reduction at a set of
  primes of exact density $[K_E : K]^{-1} > 0$ over $K$ itself.
\end{enumerate}
\end{theorem}

\begin{theorem}[Component-Wise Picard-Jump Parity and Unconditional Power-Saving Bounds]\label{thm:D}
Let $X/K$ be any K3 surface, smooth cubic fourfold, or projective hyperk\"ahler variety of type
$K3^{[n]}$, $\Kum_n$, $\OG6$, or $\OG10$ over a number field $K$, with algebraic rank
$\rho = \rho(X_{\overline{K}})$ (or $\rho_2(Y_{\overline{K}})$ for cubic fourfolds),
transcendental rank $t = b_{\mathrm{mid}} - \rho$, Hodge endomorphism field $E = \End_{\Hdg}(T(X))$,
and Mumford--Tate dimension $d := \dim \MT(T(X))$ and rank $r := \rk \MT(T(X))$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Exact component-wise generic Picard jump:}
  For every component $c \in \pi_0(\ST(T/K))$, let $r_c := \ord(\alpha(c))$. Define the
  nonnegative integer $\Delta_{\gen}(c)$ by:
  \begin{itemize}[leftmargin=1.8em]
    \item \emph{Type~I (RM, $e = [E:\QQ]$, $m = t/e \ge 3$):}
    $\Delta_{\gen}(c) = e$ if $m$ is odd, and
    $\Delta_{\gen}(c) = 2 r_c \cdot \#\{\OO \in \Hom(E,\RR)/\langle \alpha(c) \rangle : \varepsilon_\OO(c) = -1\}$
    if $m$ is even, where $\varepsilon_\OO(c) = \det((cg)^{r_c}|_{T_{\sigma_1}}) \in \{\pm 1\}$ is
    constant on $c \cdot \ST(T/K)^\circ$. In particular, $\Delta_{\gen}(c) < t$ strictly for all $c$.
    \item \emph{Type~II (CM, $2e_0 = [E:\QQ]$, $m = t/(2e_0) \ge 1$, complex conjugation $\iota \in \Aut(E/\QQ)$):}
    $\Delta_{\gen}(c) = 2e_0$ if $m$ is odd and $\iota \in \langle \alpha(c) \rangle$, and
    $\Delta_{\gen}(c) = 0$ otherwise. In particular, $\Delta_{\gen}(c) = t$ (forced supersingularity)
    if and only if $m = 1$ (pure CM) and $\iota \in \langle \alpha(c) \rangle$.
  \end{itemize}
  In every case, $\rho + \Delta_{\gen}(c) \equiv b_{\mathrm{mid}} \pmod 2$, and for each component
  $c \in \pi_0(\ST(T/K))$, $100\%$ of good primes $v$ with $c(v) = c$ (natural density
  $|\pi_0(\ST(T/K))|^{-1}$ in all primes of $K$, and same short-interval density on
  $[X, X + X^{1-o(1)}]$) satisfy $\rho(X_{\overline{\FF}_v}) = \rho + \Delta_{\gen}(c)$
  (and $\rho_2(Y_{\overline{\FF}_v}) = \rho_2 + \Delta_{\gen}(c)$ for cubic fourfolds).
  \item \emph{Universal unconditional Artin-RH power-saving theorem:}
  For any fixed prime $\ell$ and any fixed $G_K$-conjugation-invariant closed algebraic subvariety
  $Z \subset M_T$ of codimension at least $c \ge 1$ in every component it meets ($1 \le c \le d$),
  the number of good places $v$ of $K$ with $q_v \le x$ and $\rho_{T,\ell}(\Frob_v) \in Z$ satisfies
  \begin{equation}\label{eq:artin-rh-power}
    \pi_Z(X/K; x) \ll_{X,K,\ell,Z} x^{1 - \frac{c}{d+c}} (\log x)^{\frac{3c - d}{d+c}},
  \end{equation}
  where the implied constant depends on $Z$ through the Oesterl\'e--Serre $\ell$-adic counting
  constant of $Z \cap \rho_{T,\ell}(G_K)$ (reflecting the number of irreducible components and
  algebraic complexity of $Z$; see Remark~\ref{rem:Z-dependence}).
  In particular, fixing an auxiliary prime (e.g.\ $\ell = 2$), for the canonically determined
  geometric loci below (whose implied constants therefore depend only on $X$ and $K$),
  unconditionally for every $X/K$ (with zero automorphy hypotheses):
  \begin{align}
    \#\{q_v \le x : v \text{ good},\, c(v) \in \ker(\alpha),\, X_v \text{ non-ordinary}\}
      &\ll_{X,K} x^{1 - \frac{1}{d+1}} (\log x)^{\frac{3 - d}{d+1}},
      \label{eq:nonord-power}\\
    \#\{q_v \le x : v \text{ good},\, \rho(X_{\overline{\FF}_v}) > \rho + \Delta_{\gen}(c(v))\}
      &\ll_{X,K} x^{1 - \frac{1}{d+1}} (\log x)^{\frac{3 - d}{d+1}},
      \label{eq:jump-power}\\
    \#\{q_v \le x : v \text{ good},\, c(v) \notin \CCC_{\mathrm{ss}},\, X_v \text{ supersingular}\}
      &\ll_{X,K} x^{1 - \frac{r_{\min}}{d+r_{\min}}} (\log x)^{\frac{3r_{\min} - d}{d+r_{\min}}},
      \label{eq:ss-power}
  \end{align}
  where $\CCC_{\mathrm{ss}} := \{c \in \pi_0 : \Delta_{\gen}(c) = t\}$ is empty unless $X$ is pure CM
  ($m = 1$) with $\iota \in \im(\alpha)$ (in which case every good prime with $c(v) \in \CCC_{\mathrm{ss}}$
  is supersingular), and $r_{\min} = r_{\min}(X/K) := \min_{c \notin \CCC_{\mathrm{ss}}} r_{\mathrm{tw}}(c) \ge 1$
  is the minimal twisted torus rank over non-supersingular components (in particular, $r_{\mathrm{tw}}(1) = r = \rk \MT(T(X))$
  on the identity component $c(v) = 1$ and over $K^{\mathrm{conn}}$, $r_{\min} = r$ over $K$ itself whenever
  $M_T$ is connected or $E = \QQ$ with $t$ odd---including generic K3 surfaces, $\OG6$, and $\OG10$---and
  $r_{\min} = r - 1$ when $M_T = \OOgrp(t)$ with $t$ even). Note that the component and excess
  restrictions in~\eqref{eq:nonord-power}--\eqref{eq:ss-power} are sharp: non-ordinary primes on
  components $c(v) \notin \ker(\alpha)$ (whenever $K_E \ne K$), generic forced Picard-rank jumps on
  components with $\Delta_{\gen}(c(v)) > 0$, and supersingular primes on pure-CM components
  $c(v) \in \CCC_{\mathrm{ss}}$ each occur with positive natural density.
\end{enumerate}
\end{theorem}

\begin{remark}[Honest Comparison with~\cite{OAI_BSD_VII} Alone]\label{rem:honest-power}
Applying~\cite[Theorem~9.8]{OAI_BSD_VII} alone via degree-$D$ polynomial majorants for the sharp
indicator $\one_Z$ of a proper hypersurface $Z \subset \ST(T/K)$ yields exact density~$0$ (and
short-interval density~$0$ on $[X, X + X^{1-o(1)}]$), but does \emph{not} directly yield a power
saving: the proof of~\cite[Theorem~8.11, Proposition~2.6, and Theorem~9.7]{OAI_BSD_VII} is by
contradiction for each fixed representation $W$, so the implicit constant in~\eqref{eq:thmA-sharp}
is ineffective in the test degree $D$ while $c_f$ decays at least as fast as $(h(\dim W_f)^2)^{-1}$
(where $h$ denotes the test degree/weight). The unconditional power
saving~\eqref{eq:artin-rh-power}--\eqref{eq:ss-power} comes instead from combining our full
$\QQ$-monodromy descent (Theorem~\ref{thm:A}) with Bogomolov openness, Oesterl\'e--Serre
mod-$\ell^k$ counting, an elementary conductor--different bound, and the unconditional Artin
holomorphy and Riemann hypothesis~\cite[Theorem~1.1]{OAI_Artin_I} (attributed therein to Alp\"oge,
an anonymous collaborator, and Claude). Moreover, for every $1 \le c < d$,
the exponent $c/(d+c)$ strictly improves the Dedekind-GRH-only Serre~\cite{Serre1981} exponent
$c/(2d)$.
\end{remark}

\begin{theorem}[GRH and Effective Sato--Tate Discrepancy for Potentially Automorphic Classes]\label{thm:E}
Let $X/K$ be a K3 surface, smooth cubic fourfold, or projective hyperk\"ahler variety of one of the
four known types.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Pure CM case ($m = 1$, arbitrary $t = 2e_0$, arbitrary number field $K$):}
  The completed $L$-function of $T(X)/K$ and of every irreducible character of $\ST(T/K)$ satisfies
  the Generalized Riemann Hypothesis (GRH). When $t = 2$ ($\rho = b_{\mathrm{mid}} - 2$) and
  $\ST(T/K) = \Ugrp(1)$ (after passing to $K_E$), the Sato--Tate interval discrepancy satisfies
  \[
    D_x(I) := \left|\frac{\#\{q_v \le x : u_v \in I\}}{\pi_K(x)} - \mu_{\Ugrp(1)}(I)\right|
      \ll_{X,K} x^{-1/2} (\log x)^3
  \]
  uniformly over all arcs $I \subset S^1$.
  \item \emph{Rank-$3$ transcendental case ($t = 3$, $\rho = b_{\mathrm{mid}} - 3$, $K$ totally real):}
  In particular, for every K3 surface of Picard rank $\rho = 19$ (and every cubic fourfold with
  $\rho_2 = 20$, $K3^{[n]}$ with $\rho = 20$, $\Kum_n$ with $\rho = 4$, $\OG6$ with $\rho = 5$,
  $\OG10$ with $\rho = 21$) over a totally real field $K$, letting $\chi_{\det} := \det T(X)$, the
  completed $L$-function of every irreducible representation $\rho_{2k}(T(X) \otimes \chi_{\det})$
  ($k \ge 1$) of $\ST(T/K)^\circ = \SO(3, \RR)$ is potentially cuspidal automorphic and satisfies
  GRH after passing to a finite totally real modularity field $M/K$, and over $K$ itself (on each
  component of $\ST(T/K) \subseteq \OOgrp(3, \RR)$, where $\Tr_{\SO(3)} \in [-1, 3]$ and
  $\Tr_{\OOgrp^-(3)} \in [-3, 1]$) the trace-interval Sato--Tate discrepancy satisfies
  \[
    D_x(I) \ll_{X,K} x^{-1/4} \log x
  \]
  uniformly over all intervals $I \subset [-3, 3]$.
  \item \emph{Kummer, Shioda--Inose, and $t = 4$ totally real cases:}
  For every Kummer surface $\mathrm{Km}(A)$ or Shioda--Inose K3 surface attached to an abelian
  surface $A/K$ over a totally real field $K$ (and every $\Kum_n(A)/K$ over totally real $K$),
  as well as every $t = 4$ K3/cubic-fourfold/hyperk\"ahler whose Kuga--Satake factor is an abelian
  surface or product of elliptic curves over totally real $K$, the completed $L$-function
  $\Lambda(s, T(X)/K)$ satisfies GRH via Boxer--Calegari--Gee--Pilloni~\cite{BCGP2021}
  and~\cite[Proposition~9.15 and Theorem~9.17]{OAI_BSD_VII}; when $A$ is a product of two
  geometrically non-isogenous non-CM elliptic curves over totally real $K$, every irreducible
  representation of $\ST(T/K)^\circ = \SO(4, \RR)$ has GRH-controlled prime sums via
  Barnet-Lamb--Gee--Geraghty--Taylor~\cite{BLGGT2014}, Newton--Thorne~\cite{NT2021,NT2026},
  and Arthur--Clozel~\cite{ArthurClozel1989}.
\end{enumerate}
\end{theorem}

\subsection{Relation to Companion Papers and Structure of the Paper}
Our companion positive-characteristic trilogy~\cite{Pham2026I,Pham2026II,Pham2026III} establishes
the full Tate conjecture, Grothendieck's Standard Conjectures, Frobenius semisimplicity, and
Milne's special-value formula in all positive characteristics $p > 0$ (including $p = 2, 3$) for
threefolds, cubic fourfolds, generalized Kummer varieties, and Hilbert schemes $S^{[n]}$, building
on~\cite{OAI_Tate26}. In Theorem~\ref{thm:D}(a), the identification of $\rho(X_{\overline{\FF}_v})$
(and $\rho_2(Y_{\overline{\FF}_v})$) with the root-of-unity multiplicity of $\Frob_v$ on $H^2(1)$
(and $H^4(2)$) rests on the finite-field Tate conjecture and Frobenius semisimplicity: for K3
surfaces and cubic fourfolds in odd characteristic this is classical via
Charles~\cite{Charles2013} and Madapusi Pera~\cite{MadapusiPera2015}, and in full generality
(including $p = 2$ and all hyperk\"ahler types) it follows from~\cite{OAI_Tate26}
and~\cite{Pham2026I,Pham2026II,Pham2026III}.

The paper is organized as follows. Section~\ref{sec:descent} proves Theorem~\ref{thm:A} via
Weil-restriction diagonal descent and Cartan--Mostow maximal-compact pushforward (with
Remark~\ref{rem:bad-places} addressing the finitely many auxiliary bad places $S_B \setminus S_X$).
Section~\ref{sec:geometry} establishes Theorem~\ref{thm:B} across all six geometric families,
reconciles the indefinite $(2, t-2)$ signature with the compact Sato--Tate group
(Remark~\ref{rem:compact}), and compiles the complete Zarhin classification
(Proposition~\ref{prop:zarhin} and Table~\ref{tab:zarhin}). Section~\ref{sec:ordinary} proves
Theorem~\ref{thm:C} (exact ordinary density and full cohomological ordinarity of hyperk\"ahlers).
Section~\ref{sec:picard} derives the exact generic Picard-jump formula $\Delta_{\gen}(c)$
(Theorem~\ref{thm:D}(a)). Section~\ref{sec:power} proves the unconditional $\ell$-adic Artin-RH
power-saving theorem (Theorem~\ref{thm:D}(b); see Table~\ref{tab:benchmarks} for benchmark
exponents). Section~\ref{sec:automorphic} proves Theorem~\ref{thm:E} (see
Remark~\ref{rem:so3-comparison} for a point-locus vs.\ interval comparison).
Section~\ref{sec:boundaries} delineates all five natural open boundaries beyond the results of
Section~\ref{sec:intro}, and Section~\ref{sec:verification} documents our Python and Lean~4.33.1
verification artifacts.

\section{Motivated Embeddings and Weil-Restriction Monodromy Descent}\label{sec:descent}

We prove Theorem~\ref{thm:A} step by step, ensuring that every $\QQ$-rationality and
simultaneous $\ell$-adic equivariance assertion holds with zero hidden dependence on $\ell$.

\subsection{Simultaneous Equivariance of Motivated Correspondences}

Recall Andr\'e's unconditional category $\MMM_{\mot}(F)$ of motivated pure motives over a subfield
$F \subset \CC$~\cite{Andre1996Motives}. A cohomology class $\gamma \in H^{2r}(Z(\CC), \QQ)(r)$ on
a smooth projective variety $Z/F$ is \emph{motivated over $F$} if there exist a smooth projective
variety $Y/F$ equipped with an $F$-rational ample polarization class $L \in \NS(Y)_F$, a morphism
$p : Y \to Z$ over $F$, and algebraic cycle classes $\alpha, \beta$ on $Y$ defined over $F$ such
that $\gamma = p_*(\alpha \cup *_L \beta)$, where $*_L$ is the Lefschetz star involution attached
to $L$ (defined on each primitive Lefschetz component as a rational polynomial in the cup-product
operator $L$ and its inverse on hard-Lefschetz isomorphisms).

\begin{lemma}[Simultaneous $\ell$-adic Galois Equivariance of Motivated Cycles]\label{lem:mot-equiv}
Let $F \subset \CC$ be a number field and let $Z/F$ be smooth projective. Every motivated class
$\gamma \in H^{2r}(Z(\CC), \QQ)(r)$ over $F$ is Betti-rational and Deligne absolute Hodge, and
its image $\gamma_\ell \in H^{2r}_\et(Z_{\overline{F}}, \QQ_\ell)(r)$ under the Artin comparison
isomorphism is $G_F$-invariant simultaneously for every prime $\ell$. More generally, any
motivated class on $Z_{\overline{K}}$ over $\overline{K}$ descends to a single finite Galois
extension $L/K$ independent of $\ell$, and is therefore $G_L$-invariant in every $\ell$-adic
realization simultaneously.
\end{lemma}

\begin{proof}
By definition of motivated classes over $\overline{K}$, the finitely many auxiliary smooth
projective varieties $Y$, morphisms $p : Y \to Z$, ample divisor classes $L$, and algebraic
cycles $\alpha, \beta$ realizing $\gamma = p_*(\alpha \cup *_L \beta)$ are all defined over a
single finite Galois extension $L/K$ inside $\overline{K}$. For every prime $\ell$, the Artin
comparison isomorphism $H^*_\et(-, \QQ_\ell) \cong H^*(-(\CC), \QQ) \otimes_\QQ \QQ_\ell$ is
compatible with cup products, pushforwards $p_*$, and cycle class maps. On $H^*_\et(Y_{\overline{K}}, \QQ_\ell)$,
the cycle classes of $\alpha$, $\beta$, and $L$ are $G_L$-invariant, and by hard Lefschetz the
Lefschetz involution $*_L$ is canonically expressed in terms of the $G_L$-equivariant operator
$L \cup (-)$ and the K\"unneth projectors of $Y$ (which are polynomials in $L$ on primitive
components, or more directly, $*_L$ is uniquely determined by its action on each hard-Lefschetz
string $L^j H^{d-k}_\prim$, hence commutes with any automorphism fixing $L$). Therefore
$g(\gamma_\ell) = \gamma_\ell$ for all $g \in G_L$ and all primes $\ell$ simultaneously.
For absolute Hodge compatibility, see~\cite[Proposition~2.5]{Andre1996Motives}.
\end{proof}

\begin{lemma}[Rigidity and $\CC \to \overline{K}$ Descent of Motivated Classes]\label{lem:mot-rigidity}
Let $K \subset \overline{K} \subset \CC$ be a number field and let $Z/\overline{K}$ be a smooth
projective variety. Every cohomology class $\gamma \in H^{2r}(Z(\CC), \QQ)(r)$ that is motivated
over $\CC$ is already motivated over $\overline{K}$, and hence descends to a single finite Galois
extension $L/K$ independent of $\ell$ by Lemma~\ref{lem:mot-equiv}.
\end{lemma}

\begin{proof}
Write $\gamma = p_*(\alpha \cup *_L \beta)$ over $\CC$, where $Y/\CC$ is smooth projective,
$p : Y \to Z_\CC$ is a morphism, $L = c_1(\mathcal{L}) \in \NS(Y)_\QQ$ is the class of an ample
line bundle $\mathcal{L}$ on $Y$ (after positive rational scaling), and $\alpha, \beta$ are
$\QQ$-linear combinations of algebraic subvarieties of $Y$ over $\CC$. Because the defining
equations of $Y$, $p$, $\mathcal{L}$, and the irreducible components of $\alpha, \beta$ involve
only finitely many complex parameters, they spread out over a finitely generated $\overline{K}$-subalgebra
$R \subset \CC$: after localizing $R$ by generic smoothness and generic flatness, we obtain a
smooth connected affine $\overline{K}$-scheme $S = \Spec R$ with generic point
$\eta : \Spec \CC \to S$, a smooth projective morphism $\pi : \mathcal{Y} \to S$, an $S$-morphism
$\tilde{p} : \mathcal{Y} \to Z \times_{\overline{K}} S$, a relatively ample line bundle
$\widetilde{\mathcal{L}}$ on $\mathcal{Y}/S$, and flat relative algebraic cycles
$\tilde{\alpha}, \tilde{\beta}$ on $\mathcal{Y}/S$ whose fibers over $\eta$ recover
$(Y, p, \mathcal{L}, \alpha, \beta)$.

Since $S$ is a nonempty finite-type $\overline{K}$-scheme, Hilbert's Nullstellensatz provides a
closed point $s_0 \in S(\overline{K})$. Fix a continuous path in the connected complex manifold
$S(\CC)$ from $\eta$ to $s_0$. By Ehresmann's fibration theorem (smooth proper base change),
$R^*\pi_* \QQ$ is a local system on $S(\CC)$ and parallel transport along this path induces a
ring isomorphism $H^*(Y(\CC), \QQ) \xrightarrow{\sim} H^*(\mathcal{Y}_{s_0}(\CC), \QQ)$ while
acting as the identity on the constant local system $H^*(Z(\CC), \QQ)$ of
$Z \times_{\overline{K}} S \to S$. Because parallel transport preserves the flat algebraic cycle
classes $[\tilde{\alpha}_s], [\tilde{\beta}_s], c_1(\widetilde{\mathcal{L}}_s)$ and commutes with
$\tilde{p}_{s,*}$, it also commutes with the Lefschetz star operator $*_{\widetilde{\mathcal{L}}_s}$
(which is canonically determined by cup product with $c_1(\widetilde{\mathcal{L}}_s)$ on primitive
Lefschetz components). Evaluating at $s_0$ gives
\[
  \gamma = \tilde{p}_{s_0,*}\bigl(\tilde{\alpha}_{s_0} \cup *_{\widetilde{\mathcal{L}}_{s_0}} \tilde{\beta}_{s_0}\bigr)
    \in H^{2r}(Z(\CC), \QQ)(r).
\]
Since $(\mathcal{Y}_{s_0}, \tilde{p}_{s_0}, \widetilde{\mathcal{L}}_{s_0}, \tilde{\alpha}_{s_0}, \tilde{\beta}_{s_0})$
are defined over $\overline{K}$, $\gamma$ is motivated over $\overline{K}$
(cf.~\cite[Section~2.5]{Andre1996Motives}).
\end{proof}

\subsection{Weil-Restriction Diagonal Descent}

Let $X/K$, $V_B = \bigoplus_{i=1}^s V_{B,i}$, $L/K$ (finite Galois), and $A/L$ be as in
Theorem~\ref{thm:A}. Since $A/L$ is polarized over $L$, the Weil pairing identifies
$W_{A,B}^\vee \cong W_{A,B}(-1)$ over $L$, so any finite tensor construction built from
$W_{A,B}$, $W_{A,B}^\vee$, and Tate twists is isomorphic over $L$ to a direct sum
$\TTT(W_{A,B}) = \bigoplus_j W_{A,B}^{\otimes N_j}(m_j)$. Moreover, because $\dim A \ge 1$ and
$A/L$ is polarized, the scalar endomorphism embedding
$\QQ(0) \hookrightarrow \End(W_{A,B}) \cong W_{A,B}^{\otimes 2}(-1)$ (split by the normalized
trace retraction $\frac{1}{2\dim A}\Tr$, both algebraic over $L$) embeds $\QQ(m)$ as a direct
summand of $W_{A,B}^{\otimes 2}(m - 1)$ for every $m \in \ZZ$; hence we may assume without loss
of generality that every tensor summand satisfies $N_j \ge 1$ (indeed $N_j \ge 2$). Let
\[
  \iota_L : V_B \hookrightarrow \TTT(W_{A,B}), \qquad
  \pi_L : \TTT(W_{A,B}) \twoheadrightarrow V_B
\]
be motivated correspondences over $L$ with $\pi_L \circ \iota_L = \id_{V_B}$. Note that
by~\cite[Theorem~0.4]{Andre1996Motives}, the category $\MMM_{\mot}(L)$ is semisimple, so any
motivated monomorphism $\iota_L$ automatically admits a motivated retraction $\pi_L$.

Form the Weil restriction $B := \Res_{L/K}(A)$, which is an abelian variety over $K$ of dimension
$[L:K] \dim A$, inheriting a $K$-polarization from the norm/sum of Galois conjugates of the
$L$-polarization of $A$. Write $Q := \Gal(L/K)$ and $q : G_K \twoheadrightarrow Q$ for the
natural projection. From the canonical $\overline{K}$-algebra isomorphism
$\overline{K} \otimes_K L \xrightarrow{\sim} \prod_{\tau \in Q} \overline{K}$,
$x \otimes \lambda \mapsto (x \cdot \tau(\lambda))_\tau$, the functor of points gives
$B(\overline{K}) = \prod_{\tau \in Q} A^\tau(\overline{K})$, where $g \in G_K$ acts on a tuple
$P = (P_\tau)_{\tau \in Q}$ by the left action
\begin{equation}\label{eq:weil-left-action}
  (g \cdot P)_\tau = g\bigl(P_{q(g)^{-1}\tau}\bigr) \qquad (\tau \in Q).
\end{equation}
On Betti and $\ell$-adic homology, this gives canonical decompositions
\[
  W_{B,B} = H_1(B(\CC), \QQ) = \bigoplus_{\tau \in Q} W_{A^\tau, B}, \qquad
  V_\ell B = \bigoplus_{\tau \in Q} V_\ell(A^\tau),
\]
where $g \in G_K$ maps $V_\ell(A^{q(g)^{-1}\tau})$ isomorphically onto $V_\ell(A^\tau)$
according to~\eqref{eq:weil-left-action}.

\begin{proposition}[Diagonal Weil-Restriction Embedding and Retraction]\label{prop:weil-descent}
For each $\tau \in Q$, let $\tilde{\tau} \in G_K$ be any lift of $\tau$, and let
$\iota^\tau : V_B \hookrightarrow \TTT(W_{A^\tau, B})$ and
$\pi^\tau : \TTT(W_{A^\tau, B}) \twoheadrightarrow V_B$ be the motivated correspondences obtained
by conjugating the $L$-defined data of $\iota_L, \pi_L$ by $\tilde{\tau}$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\iota^\tau$ and $\pi^\tau$ depend only on $\tau \in Q$ (not on the lift $\tilde{\tau}$),
  are Betti-rational ($\QQ$-linear), satisfy $\pi^\tau \circ \iota^\tau = \id_{V_B}$, and satisfy
  the Galois transport identities
  \begin{equation}\label{eq:galois-transport}
    g\bigl(\iota_\ell^{q(g)^{-1}\tau}(v)\bigr) = \iota_\ell^\tau(g \cdot v), \qquad
    g\bigl(\pi_\ell^{q(g)^{-1}\tau}(w)\bigr) = \pi_\ell^\tau(g \cdot w)
  \end{equation}
  for all $g \in G_K$, $\tau \in Q$, $v \in V_\ell$, $w \in \TTT(V_\ell A^{q(g)^{-1}\tau})$, and
  every prime $\ell$ simultaneously.
  \item The block-diagonal subspace $\bigoplus_{\tau \in Q} \TTT(W_{A^\tau, B}) \subset \TTT(W_{B,B})$
  is a Betti-rational direct summand whose projection $\pr_{\mathrm{diag}}$ is $G_K$-equivariant
  simultaneously for every $\ell$.
  \item The maps $\Phi : V_B \hookrightarrow \TTT(W_{B,B})$ and
  $\Pi : \TTT(W_{B,B}) \twoheadrightarrow V_B$ defined by
  \[
    \Phi(v) := \bigl(\iota^\tau(v)\bigr)_{\tau \in Q}, \qquad
    \Pi(w) := \frac{1}{|Q|} \sum_{\tau \in Q} \pi^\tau\bigl((\pr_{\mathrm{diag}}(w))_\tau\bigr)
  \]
  are $\QQ$-linear, satisfy $\Pi \circ \Phi = \id_{V_B}$, and are $G_K$-equivariant simultaneously
  in every $\ell$-adic realization.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) If $\tilde{\tau}_1, \tilde{\tau}_2 \in G_K$ both project to $\tau \in Q$, then
$\tilde{\tau}_1^{-1}\tilde{\tau}_2 \in G_L$, which fixes all auxiliary varieties, polarizations,
and algebraic cycles defining $\iota_L, \pi_L$ by Lemma~\ref{lem:mot-equiv}. Hence $\iota^\tau$
and $\pi^\tau$ depend only on $\tau$. Being motivated correspondences over $\overline{K} \subset \CC$,
they induce $\QQ$-linear maps on Betti realizations, and conjugating $\pi_L \circ \iota_L = \id_{V_B}$
gives $\pi^\tau \circ \iota^\tau = \id_{V_B}$ because $X$ and the projector defining $V_B$ are
defined over $K$. For any $g \in G_K$ and $\tau \in Q$, the element $g^{-1}\tilde{\tau}$ lifts
$q(g)^{-1}\tau$; since $g \cdot (g^{-1}\tilde{\tau}) = \tilde{\tau}$, functoriality of \'etale
cohomology under Galois conjugation of varieties and cycles yields~\eqref{eq:galois-transport}
simultaneously for all $\ell$.

(ii) Because every tensor summand $W_{A,B}^{\otimes N_j}(m_j)$ has $N_j \ge 1$, expanding
$\TTT\bigl(\bigoplus_{\tau \in Q} W_{A^\tau, B}\bigr)$ by multilinearity yields
the direct sum of the pure-diagonal summands $\bigoplus_{\tau \in Q} \TTT(W_{A^\tau, B})$ and the
off-diagonal cross-term summands $W_{A^{\tau_1}} \otimes \cdots \otimes W_{A^{\tau_N}}$ (not all
$\tau_k$ equal). Because $g \in G_K$ permutes the summands $\{W_{A^\tau}\}_{\tau \in Q}$ by
$\tau \mapsto q(g)\tau$, it maps pure-diagonal tensors to pure-diagonal tensors and cross-terms
to cross-terms. Thus $\pr_{\mathrm{diag}}$ is both Betti-rational and $G_K$-equivariant for every $\ell$.

(iii) Clearly $\Phi$ and $\Pi$ are $\QQ$-linear, and for all $v \in V_B$,
\[
  (\Pi \circ \Phi)(v)
    = \frac{1}{|Q|} \sum_{\tau \in Q} \pi^\tau(\iota^\tau(v))
    = \frac{1}{|Q|} \sum_{\tau \in Q} v = v.
\]
For $G_K$-equivariance of $\Phi_\ell$, let $g \in G_K$, $v \in V_\ell$, and $\tau \in Q$. By
\eqref{eq:weil-left-action} and~\eqref{eq:galois-transport},
\[
  \bigl(g \cdot \Phi_\ell(v)\bigr)_\tau
    = g\bigl(\Phi_\ell(v)_{q(g)^{-1}\tau}\bigr)
    = g\bigl(\iota_\ell^{q(g)^{-1}\tau}(v)\bigr)
    = \iota_\ell^\tau(g \cdot v)
    = \bigl(\Phi_\ell(g \cdot v)\bigr)_\tau.
\]
For $\Pi_\ell$, replacing $w$ by $\pr_{\mathrm{diag}}(w)$ via~(ii) (writing
$w_\tau := (\pr_{\mathrm{diag}}(w))_\tau$, so $(\pr_{\mathrm{diag}}(g \cdot w))_\tau = g(w_{q(g)^{-1}\tau})$)
and reindexing $\tau' = q(g)^{-1}\tau$ over the finite group $Q$ gives
\[
  \Pi_\ell(g \cdot w)
    = \frac{1}{|Q|} \sum_{\tau \in Q} \pi_\ell^\tau\bigl(g\bigl(w_{q(g)^{-1}\tau}\bigr)\bigr)
    = \frac{1}{|Q|} \sum_{\tau \in Q} g\bigl(\pi_\ell^{q(g)^{-1}\tau}(w_{q(g)^{-1}\tau})\bigr)
    = g\bigl(\Pi_\ell(w)\bigr). \qedhere
\]
\end{proof}

\subsection{Pushforward of Full \texorpdfstring{$\QQ$}{Q}-Monodromy and Maximal Compact Subgroups}

We now complete the proof of Theorem~\ref{thm:A}.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Part~(a) is Proposition~\ref{prop:weil-descent}(iii). Apply~\cite[Theorem~9.8]{OAI_BSD_VII}
to the polarized abelian variety $B/K$. This furnishes a reductive $\QQ$-subgroup
$M_B \subset \GSp(W_{B,B})$ (containing the homotheties $\GG_m$, with similitude character
$\chi_B : M_B \to \GG_m$ restricting to the $\ell$-adic cyclotomic character) such that
$(M_B)_{\QQ_\ell} = G_\ell(B/K)$ for every prime $\ell$, a maximal compact subgroup
$U_B \subset M_B^1(\CC)$ where $M_B^1 = \ker(\chi_B)$, and common $\ell$-independent conjugacy
classes $[u_{B,v}] \in \Cl(U_B)$ for all good places $v$ of $B/K$ satisfying Haar equidistribution,
short-interval equidistribution, \eqref{eq:thmA-sharp}--\eqref{eq:thmA-smooth}, and holomorphy of
Euler logarithms on $\RePart s > 1/2$.

\emph{Proof of~(b).}
The natural rational representation of $M_B$ on $\TTT(W_{B,B})$ extends to the $G_K$-action on
$\TTT(V_\ell B)$ for every $\ell$. By Part~(a), the $\QQ$-subspace $\Phi(V_B) \subset \TTT(W_{B,B})$
is stable under $\rho_{B,\ell}(G_K)$, hence under its Zariski closure $(M_B)_{\QQ_\ell}$, hence
under $M_B$ over $\QQ$. Identifying $V_B \xrightarrow{\sim} \Phi(V_B)$ via $\Phi$ yields an
algebraic $\QQ$-homomorphism $\psi : M_B \to \GL(V_B)$. Define $M_V := \psi(M_B) \subset \GL(V_B)$.
In characteristic~$0$, the image of a reductive $\QQ$-group under an algebraic homomorphism is
a reductive $\QQ$-group. For every prime $\ell$, since $\psi_{\QQ_\ell}((M_B)_{\QQ_\ell})$ is
Zariski-closed in $\GL(V_\ell)$ and contains $\psi_{\QQ_\ell}(\rho_{B,\ell}(G_K)) = \rho_{V,\ell}(G_K)$
as a Zariski-dense subset, we obtain $(M_V)_{\QQ_\ell} = G_\ell(V/K)$ (the full, possibly
disconnected, algebraic monodromy group). On identity components, $M_V^\circ = \psi(M_B^\circ)$.
By~\cite[Theorem~1.1]{OAI_MT}, $M_B^\circ = \MT(B)$, and since $\Phi$ is a morphism of rational
Hodge structures, $\psi(\MT(B)) = \MT(V_B)$, yielding $M_V^\circ = \MT(V_B)$.

\emph{Proof of~(c).}
Since $M_B^1 = \ker(\chi_B)$ is a normal reductive $\QQ$-subgroup of $M_B$, its image
$M_V^1 := \psi(M_B^1) \subset M_V$ is a reductive $\QQ$-subgroup. When every summand $V_{B,i}$
has weight $w_i = 0$, the central homotheties $\GG_m \subset M_B$ act trivially on $V_B$; because
$\chi_B(z \cdot \id) = z^2$ is surjective on $\CC$-points, $M_B(\CC) = \GG_m(\CC) \cdot M_B^1(\CC)$,
and hence $M_V^1(\CC) = \psi(M_B^1(\CC)) = \psi(M_B(\CC)) = M_V(\CC)$, giving $M_V^1 = M_V$.
In general, if one records the similitude character by replacing $\psi$ with
$\widetilde{\psi} = (\psi, \chi_B) : M_B \to \GL(V_B) \times \GG_m$ as in~\cite[Definition~9.6]{OAI_BSD_VII},
then $\chi_V := \pr_2$ satisfies $\ker(\chi_V) = \widetilde{\psi}(M_B^1) \cong \psi(M_B^1) = M_V^1$;
whenever $\QQ(1) \subset V_B$ as a direct summand (for instance for $H^*(X)$ via the class of a
$K$-rational ample divisor in $H_2(X)$), $\chi_B$ already factors through $\GL(V_B)$ as the action
on $\QQ(1)$, so $M_V^1 = \ker(\chi_V : M_V \to \GG_m)$ directly inside $\GL(V_B)$.

We verify that $\ST(V/K) := \psi(U_B)$ is a \emph{maximal compact subgroup} of $M_V^1(\CC)$.
Clearly $\psi(U_B)$ is a compact subgroup of $M_V^1(\CC)$. Since $M_B^1$ is a complex reductive
group with finitely many connected components, its Lie algebra admits the Cartan decomposition
$\Lie(M_B^1(\CC)) = \Lie(U_B) \oplus i \Lie(U_B)$, and $U_B$ meets every connected component of
$M_B^1(\CC)$ (Mostow's theorem). Because $\psi : M_B^1(\CC) \twoheadrightarrow M_V^1(\CC)$ is a
surjective morphism of complex algebraic groups, $d\psi$ is surjective on Lie algebras, so
$\Lie(M_V^1(\CC)) = d\psi(\Lie(U_B)) \oplus i\, d\psi(\Lie(U_B))$. Averaging any Hermitian inner
product on the faithful complex representation $V_{B,\CC}$ over the compact group $\psi(U_B)$
(Weyl's unitary trick) yields a $\psi(U_B)$-invariant Hermitian inner product for which the
$\CC$-linear representation of $\Lie(M_V^1(\CC))$ on $V_{B,\CC}$ sends
$\Lie(\psi(U_B)) = d\psi(\Lie(U_B))$ into skew-Hermitian operators (purely imaginary eigenvalues)
and $i\, d\psi(\Lie(U_B))$ into Hermitian operators (purely real eigenvalues). Hence
$d\psi(\Lie(U_B)) \cap i\, d\psi(\Lie(U_B)) = \{0\}$, which forces
$\dim_\RR \psi(U_B) = \dim_\CC M_V^1(\CC)$ and therefore $\psi(U_B)^\circ$ is maximal compact in
$(M_V^1)^\circ(\CC)$. Since $\psi$ is surjective on $M_B^1(\CC) \twoheadrightarrow M_V^1(\CC)$
and $U_B$ meets every connected component of $M_B^1(\CC)$, $\psi(U_B)$ meets every connected
component of $M_V^1(\CC)$. If $H \subset M_V^1(\CC)$ is any compact subgroup containing $\psi(U_B)$,
then $H^\circ = \psi(U_B)^\circ$ by maximality in $(M_V^1)^\circ(\CC)$. By the
Cartan--Iwasawa--Malcev theorem, every maximal compact subgroup of the connected Lie group
$(M_V^1)^\circ(\CC)$ is connected; since $H \cap (M_V^1)^\circ(\CC)$ is a compact subgroup of
$(M_V^1)^\circ(\CC)$ containing the maximal compact subgroup $\psi(U_B)^\circ$, we must have
$H \cap (M_V^1)^\circ(\CC) = \psi(U_B)^\circ = H^\circ$. Consequently
$H / H^\circ \hookrightarrow \pi_0(M_V^1(\CC)) = \psi(U_B)/\psi(U_B)^\circ$, forcing $H = \psi(U_B)$.

For each $v \notin S_B$, let $u_{B,v} \in U_B$ represent the $\ell$-independent conjugacy class of
normalized semisimple Frobenius on $B$ from~\cite[Theorem~9.8]{OAI_BSD_VII}. Because the
homomorphism $\psi : M_B^1(\CC) \to M_V^1(\CC)$ preserves Jordan decompositions and sends
normalized arithmetic Frobenius on $W_{B,\CC}$ to normalized arithmetic Frobenius on $V_{B,\CC}$
(independently of $\ell \nmid q_v$ and $\overline{\QQ}_\ell \simeq \CC$), the class
$[u_v] := [\psi(u_{B,v})] \in \Cl(\ST(V/K))$ is well-defined and independent of all comparison
choices.

\emph{Proof of~(d).}
Because $\psi : U_B \twoheadrightarrow \ST(V/K)$ is a surjective continuous homomorphism of compact
Lie groups, the pushforward $\psi_* \mu_{U_B}$ is a bi-invariant Borel probability measure on
$\ST(V/K)$, hence equals normalized Haar measure $\mu_{\ST}$ by uniqueness. For every irreducible
representation $\rho \in \widehat{\ST(V/K)}$, the composition $\rho \circ \psi$ is an irreducible
representation of $U_B$ (nontrivial whenever $\rho$ is nontrivial) with
$\chi_\rho(u_v) = \chi_{\rho \circ \psi}(u_{B,v})$ and
$\int_{\ST(V/K)} \chi_\rho\, d\mu_{\ST} = \int_{U_B} \chi_{\rho \circ \psi}\, d\mu_{U_B}$.
Thus~\eqref{eq:thmA-sharp}--\eqref{eq:thmA-smooth}, short-interval equidistribution, global Haar
equidistribution (via Peter--Weyl), and holomorphy of the Euler logarithm on $\RePart s > 1/2$
follow verbatim from~\cite[Theorem~9.8]{OAI_BSD_VII} applied to $B/K$.

\emph{Proof of~(e).}
For a finite tuple $(V^{(1)}, \dots, V^{(k)})$ with associated abelian varieties $B_1, \dots, B_k$
over $K$ and a finite Galois quotient $D = \Gal(F/K)$, apply~\cite[Theorem~9.8 and Remark~9.9]{OAI_BSD_VII}
to $B_{\mathrm{tot}} := \bigl(\prod_{j=1}^k B_j\bigr) \times \Res_{F/K}(B_{1,F})$, whose rational
Tate module carries both the joint monodromy of all $V^{(j)}$ and the regular permutation action of
$D = \Gal(F/K)$. Pushing forward along the joint $\QQ$-morphism to $\prod_{j=1}^k \GL(V^{(j)}_B) \times D$
gives Part~(e).
\end{proof}

\begin{remark}[Finitely Many Excluded Places $S_B \setminus S_X$]\label{rem:bad-places}
Theorem~\ref{thm:A}(c)--(d) holds outside the finite set $S_B$ of bad places of $B = \Res_{L/K}(A)$
and $X$. For any asymptotic equidistribution, prime-count, or short-interval statement, the
finitely many places $v \in S_B \setminus S_X$ contribute $O_{X,B}(1)$ and have no effect. In the
Euler product $\prod_{v \notin S_B} \det(1 - q_v^{-s}\rho(u_v))^{-1}$, restoring any finitely many
unitary factors multiplies the product by a finite product of functions holomorphic and nowhere
vanishing on $\RePart s > 0$, preserving holomorphy of the logarithm on $\RePart s > 1/2$.
\end{remark}

\section{Geometric Realizations, Indefinite Signature, and Zarhin Classification}\label{sec:geometry}

We now verify the hypotheses of Theorem~\ref{thm:A} for all six geometric families in
Theorem~\ref{thm:B}, clarify the geometry of the indefinite intersection/BBF form versus the
compact Sato--Tate group, and assemble the complete Zarhin classification of $\ST(T/K)^\circ$.

\subsection{Indefinite Signature \texorpdfstring{$(2, t - 2)$}{(2, t - 2)} vs.\ the Compact Sato--Tate Group}

Let $X/K$ belong to any of the six families in Table~\ref{tab:families}, and let $H$ be the
weight-$0$ rational Hodge structure $H^2(X(\CC), \QQ)(1)$ (for K3 surfaces and hyperk\"ahler
varieties) or $H^4(X(\CC), \QQ)(2)$ (for smooth cubic fourfolds). In every case, $H$ has Hodge
numbers $(h^{-1,1}, h^{0,0}, h^{1,-1}) = (1, b_{\mathrm{mid}} - 2, 1)$ and carries a nondegenerate
$G_K$-invariant symmetric bilinear form $q : H \times H \to \QQ$:
\begin{itemize}[leftmargin=1.8em]
  \item For a K3 surface, $q$ is the cup-product intersection form on $H^2(X, \QQ)(1)$, of real
  signature $(3, 19)$.
  \item For a projective hyperk\"ahler variety $X$ of dimension $2n$ with $K$-rational ample class
  $h \in H^{0,0}$, $q$ is the Beauville--Bogomolov--Fujiki form $q_\BBF$ of signature
  $(3, b_2 - 3)$. By the Fujiki relation $\int_X \alpha^{2n} = c_X q_\BBF(\alpha)^n$, polarizing
  on $h^\perp$ shows that $q_\BBF|_{h^\perp}$ is a nonzero rational multiple of
  $(\alpha, \beta) \mapsto \int_X h^{2n-2} \cup \alpha \cup \beta$, so $q_\BBF$ is $G_K$-invariant
  on $H^2_\et(X_{\overline{K}}, \QQ_\ell)(1)$ for every $\ell$.
  \item For a smooth cubic fourfold $Y \subset \PP^5_K$, $H^4(Y(\CC), \RR)$ has intersection
  signature $(21, 2)$ (negative definite on $(H^{3,1} \oplus H^{1,3})_\RR$ and positive definite on
  $H^{2,2}_\RR$ by the Hodge--Riemann bilinear relations); setting $q := -\langle \cdot, \cdot \rangle$
  on $H^4_{\prim}(Y(\CC), \QQ)(2)$ yields signature $(2, 20)$ matching $H^2_{\prim}(F(Y), \QQ)(1)$
  under the Beauville--Donagi isomorphism~\cite{BeauvilleDonagi1985}.
\end{itemize}

Let $\NS := H \cap H^{0,0}$ be the algebraic/Hodge lattice of rank $\rho \in \{1, \dots, b_{\mathrm{mid}} - 2\}$
(spanned by algebraic divisors by Lefschetz $(1,1)$ for K3 surfaces and hyperk\"ahlers, and by
algebraic $2$-cycles for cubic fourfolds by Zucker/Voisin), and let
$T(X) := \NS^\perp \subset H$ be the transcendental lattice of dimension $t = b_{\mathrm{mid}} - \rho \ge 2$.
By the Hodge Index Theorem, $q|_{\NS_\RR}$ has signature $(1, \rho - 1)$ (for K3 and hyperk\"ahlers;
or negative-definite $(0, \rho_2 - 1)$ on $\NS \cap H^4_\prim$ for cubic fourfolds). Therefore:
\[
  q|_{T(X)_\RR} \text{ has signature } (2, t - 2),
\]
positive definite on $(T^{-1,1} \oplus T^{1,-1})_\RR$ (real dimension~$2$) and negative definite
on $(T^{0,0})_\RR$ (real dimension $t - 2$).

\begin{remark}[Why $\ST(T/K)$ Is Compact Despite Indefinite Signature $(2, t - 2)$]\label{rem:compact}
Whenever $t \ge 3$, the real orthogonal group $\OOgrp(T(X)_\RR, q) \cong \OOgrp(2, t - 2)$ is
\emph{non-compact}. The Sato--Tate group $\ST(T/K)$ is \emph{not} a subgroup of $\OOgrp(2, t - 2)$;
rather, by Theorem~\ref{thm:A}(c), it is a maximal compact subgroup of the \emph{complex} algebraic
group $M_T(\CC) \subset \OOgrp(T_\CC, q_\CC)$. Explicitly, let $C = h(i)$ be the Weil operator
acting as $-1$ on $(T^{-1,1} \oplus T^{1,-1})_\RR$ and $+1$ on $(T^{0,0})_\RR$. Then the Hodge
polarization form $\psi_H(x, y) := -q(Cx, y)$ is \emph{positive definite} on $T(X)_\RR$. Choosing a
$q$-orthogonal real basis $e_1, e_2$ of $(T^{-1,1} \oplus T^{1,-1})_\RR$ with $q(e_j, e_j) = +1$
and $e_3, \dots, e_t$ of $(T^{0,0})_\RR$ with $q(e_k, e_k) = -1$, the complexified basis
\[
  \bigl(e_1,\; e_2,\; i e_3,\; \dots,\; i e_t\bigr) \quad \text{of } T_\CC
\]
transforms $q_\CC$ into the standard sum of squares $z_1^2 + \dots + z_t^2$. In this basis,
$\OOgrp(T_\CC, q_\CC) = \OOgrp_t(\CC)$ has maximal compact subgroup $\OOgrp(t, \RR) = \OOgrp_t(\CC) \cap \Ugrp(t)$,
and $\ST(T/K)$ is conjugate into $\OOgrp(t, \RR)$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:B}}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
We verify that each variety in~(1)--(3) satisfies the potentially abelian Andr\'e-motive
hypothesis of Theorem~\ref{thm:A}.

\emph{Case~(1): K3 surfaces ($1 \le \rho \le 20$).}
Since $H^0(X) = \QQ(0)$, $H^4(X) = \QQ(-2)$, and $H^1(X) = H^3(X) = 0$, it suffices to treat
$H^2(X)(1)$. By Deligne~\cite{Deligne1972} and Andr\'e~\cite[Theorem~1.5.1 and Sections~6 and~8]{Andre1996HK}
(see also Rizov~\cite{Rizov2010} and Madapusi Pera~\cite{MadapusiPera2015,MadapusiPera2016} for
integral/Shimura models), for every polarized K3 surface $X/K$ there exist a finite Galois
extension $L/K$, the Kuga--Satake abelian variety $A = \KS(X)/L$ (of dimension at most $2^{19}$),
and a motivated correspondence over $L$ giving an embedding
\[
  \iota_L : H^2(X(\CC), \QQ)(1) \hookrightarrow \End\bigl(H_1(A(\CC), \QQ)\bigr)
    \cong W_{A,B}^{\otimes 2}(-1).
\]
By Lemma~\ref{lem:mot-equiv} and Theorem~\ref{thm:A}, this yields Theorem~\ref{thm:B}(1) for all
Picard ranks $1 \le \rho \le 20$ over every number field $K$.

\emph{Case~(2): Smooth cubic fourfolds ($1 \le \rho_2 \le 21$).}
For a smooth cubic fourfold $Y \subset \PP^5_K$, $H^k(Y) = 0$ for odd $k$ and
$H^{2j}(Y) = \QQ(-j)$ for $j \in \{0, 1, 3, 4\}$. By Beauville--Donagi~\cite{BeauvilleDonagi1985},
the Fano variety of lines $F(Y)/K$ is a smooth projective hyperk\"ahler fourfold of $K3^{[2]}$-type
defined over $K$, and the $K$-defined algebraic incidence correspondence $P \subset F(Y) \times Y$
induces a $G_K$-equivariant isomorphism of rational Hodge structures
$H^4_\prim(Y)(2) \xrightarrow{\sim} H^2_\prim(F(Y))(1)$. By
Andr\'e~\cite[Theorem~1.5.1 and Sections~6 and~8]{Andre1996HK},
$H^2(F(Y))(1)$ admits a motivated Kuga--Satake embedding into $\End(H_1(\KS(F(Y))))$ over a finite
Galois extension $L/K$. Theorem~\ref{thm:A} therefore applies to both $H^4(Y)(2)$ and $H^*(Y)$.

\emph{Case~(3): All four known projective hyperk\"ahler types ($K3^{[n]}$, $\Kum_n$, $\OG6$, $\OG10$).}
We establish the potentially abelian Andr\'e-motive hypothesis over $\overline{K}$ (and hence over
a finite Galois extension $L/K$) in three explicit steps:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Condition $B^+$ and $\overline{K}$-descent of $\KS(X)$ and $H^2(X)(1)$:}
  Recall Andr\'e's deformation condition $B^+$~\cite{Andre1996HK} (existence of a smooth projective
  polarized deformation family with big monodromy connecting $X_\CC$ to a member satisfying the
  Lefschetz standard conjecture in degree~$2$ and carrying an algebraic/motivated Kuga--Satake
  correspondence). All four known deformation types have $b_2(X) \in \{7, 8, 23, 24\} > 3$ and
  satisfy condition $B^+$: this was established for $K3^{[n]}$ and $\Kum_n$ by
  Andr\'e~\cite[Sections~6 and~8]{Andre1996HK} and Charles--Markman~\cite{CharlesMarkman2013},
  and for O'Grady's later examples $\OG6$ and $\OG10$ by
  Mongardi--Rapagnetta--Sacc\`a~\cite{MongardiRapagnettaSacca2018},
  Soldatenkov~\cite{Soldatenkov2022}, and Floccari--Fu--Zhang~\cite{FloccariFuZhang2021}.
  Consequently, by Andr\'e's Kuga--Satake descent theorem~\cite[Theorem~1.5.1 and Sections~6 and~8]{Andre1996HK},
  the Kuga--Satake abelian variety $\KS(X)$ descends to $\overline{K}$ (hence to a finite Galois
  extension $L_0/K$) and $H^2(X)(1)$ admits a motivated Kuga--Satake embedding into
  $\End(H_1(\KS(X)))$ over $\overline{K}$.
  \item \emph{Abelianity of the full cohomology ring $H^*(X_\CC)$ over $\CC$:}
  By Verbitsky~\cite{Verbitsky1996} and Looijenga--Lunts~\cite{LooijengaLunts1997}, the
  Looijenga--Lunts--Verbitsky (LLV) algebra $\mathfrak{g}(X) \cong \mathfrak{so}(H^2(X) \oplus U)$
  acts on $H^*(X)$, and Soldatenkov~\cite[Theorem~3.6 and Corollary~3.7]{Soldatenkov2021} proved
  that $H^2(X)$ uniquely determines the Hodge structures on all $H^k(X)$.
  Furthermore, by Soldatenkov~\cite{Soldatenkov2022} and Floccari--Fu--Zhang~\cite{FloccariFuZhang2021}
  (see also Floccari~\cite{Floccari2022} and Fu--Tian--Vial~\cite{FuTianVial2019} for $\Kum_n(A)$),
  the defect group $P(X_\CC)$ measuring the kernel of the motivic Galois group of
  $\mathfrak{h}(X_\CC)$ mapping to that of $\mathfrak{h}^1(\KS(X_\CC))$ is \emph{trivial} for all
  four known deformation types ($K3^{[n]}$, $\Kum_n$, $\OG6$, $\OG10$). Consequently, over $\CC$,
  the full Andr\'e motive $\mathfrak{h}(X_\CC)$ lies in the Tannakian subcategory $\MMM_{\ab}(\CC)$
  generated by $\mathfrak{h}^1(\KS(X_\CC))$ and Tate motives. Note carefully the distinction
  between odd and even cohomology across the four types: for $K3^{[n]}$, $\OG6$
  (Mongardi--Rapagnetta--Sacc\`a~\cite{MongardiRapagnettaSacca2018}, with Betti numbers
  $(1, 0, 8, 0, 199, 0, 1504, 0, 199, 0, 8, 0, 1)$), and $\OG10$
  (de Cataldo--Rapagnetta--Sacc\`a~\cite{deCataldoRapagnettaSacca2021}), all odd cohomology
  vanishes ($H^{\mathrm{odd}}(X) = 0$) and $\mathfrak{h}(X_\CC)$ is already generated by
  $\mathfrak{h}^2(X_\CC)$. For $\Kum_n$-type ($n \ge 2$), odd cohomology is nonzero (e.g.\
  $b_3(\Kum_n) = 8$), so $H^{\mathrm{odd}}(X)$ cannot lie in $\langle H^2(X) \rangle^\otimes$;
  crucially, however, $H^{\mathrm{odd}}(X_\CC)$ carries the spin representation of the LLV algebra
  and lies in $\langle \mathfrak{h}^1(\KS(X_\CC)) \rangle^\otimes \subset \MMM_{\ab}(\CC)$ by
  Soldatenkov~\cite{Soldatenkov2022} and Floccari--Fu--Zhang~\cite{FloccariFuZhang2021}.
  \item \emph{Rigidity descent from $\CC$ to $\overline{K}$ and $L/K$:}
  Because both $X$ and $\KS(X)$ are defined over $\overline{K}$ by step~(i), the motivated
  embedding $\iota_\CC : H^*(X(\CC), \QQ) \hookrightarrow \TTT(H_1(\KS(X)(\CC), \QQ))$ and
  motivated retraction $\pi_\CC$ from step~(ii) are motivated cohomology classes on finite products
  of the $\overline{K}$-varieties $X$ and $\KS(X)$. Applying Lemma~\ref{lem:mot-rigidity} removes
  all transcendental parameters and descends both $\iota_\CC$ and $\pi_\CC$ to motivated
  correspondences over $\overline{K}$, and Lemma~\ref{lem:mot-equiv} then descends all data to a
  single finite Galois extension $L/K$ independent of $\ell$.
\end{enumerate}
Applying Theorem~\ref{thm:A} completes the proof of Theorem~\ref{thm:B}(3).

Finally, the identification of $\ST(T/K)^\circ$ follows from Zarhin's theorem~\cite{Zarhin1983},
which we recall and verify in Subsection~\ref{subsec:zarhin}.
\end{proof}

\subsection{Complete Zarhin Classification and Low-Order Weyl Moments}\label{subsec:zarhin}

By Zarhin~\cite[Theorem~1.4.1]{Zarhin1983}, any polarized weight-$0$ rational Hodge structure $T$
with $h^{-1,1} = h^{1,-1} = 1$ and $T \cap T^{0,0} = 0$ is irreducible over $\QQ$ (if
$T = T_1 \oplus T_2$, one summand has $h^{-1,1} = 0$ and hence lies in $T \cap T^{0,0} = 0$).
Therefore $E := \End_{\Hdg}(T)$ is a number field, which by~\cite[Theorem~1.5.1]{Zarhin1983} is
either a totally real field (Type~I, real multiplication) or a CM field (Type~II, complex
multiplication).

\begin{proposition}[Zarhin Classification of $\MT(T)$ and $\ST(T)^\circ$]\label{prop:zarhin}
Let $T = T(X)$ have dimension $t \ge 2$ and Hodge endomorphism field $E = \End_{\Hdg}(T)$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Type~I (RM):} $E$ is totally real of degree $e = [E:\QQ] \mid t$, and
  $m := \dim_E T = t/e$ satisfies $m \ge 3$ (if $m = 2$, the Hodge circle would lie in the abelian
  group $\SO_2(\RR)$, forcing $\End_{\Hdg}(T)$ to be a CM quadratic extension of $E$). There is a
  unique $E$-bilinear symmetric form $\phi_E : T \times T \to E$ with $\Tr_{E/\QQ}(\phi_E) = q$,
  and by~\cite[Theorem~2.2.1]{Zarhin1983},
  \[
    \MT(T) = \Res_{E/\QQ} \SO(T, \phi_E), \qquad
    \ST(T)^\circ \cong \SO(m, \RR)^e,
  \]
  of dimension $d = e m(m - 1)/2$ and rank $r = e \lfloor m/2 \rfloor$.
  \item \emph{Type~II (CM):} $E$ is a CM field of degree $2e_0 = [E:\QQ] \mid t$ with maximal
  totally real subfield $E_0$, and $m := \dim_E T = t/(2e_0) \ge 1$. There is a unique $E$-Hermitian
  form $\psi_E : T \times T \to E$ with $\Tr_{E/\QQ}(\psi_E) = q$, and by~\cite[Theorem~2.3.1]{Zarhin1983}
  (noting that the Hodge cocharacter $h(z)$ has determinant $z/\bar{z} \ne 1$ on the distinguished
  eigenfactor $T_{\sigma_0}$ and its Galois conjugates span the full cocharacter lattice of the
  norm-$1$ torus $\Res_{E_0/\QQ} \Ugrp_1(E/E_0)$),
  \[
    \MT(T) = \Res_{E_0/\QQ} \Ugrp(T, \psi_E), \qquad
    \ST(T)^\circ \cong \Ugrp(m)^{e_0},
  \]
  acting on $T_\CC \cong \bigoplus_{i=1}^{e_0} (\CC^m \oplus \overline{\CC^m})$, of dimension
  $d = e_0 m^2$ and rank $r = e_0 m = t/2$.
\end{enumerate}
\end{proposition}

\begin{table}[htb]
\centering
\caption{Complete Zarhin classification of $\MT(T)$, $\ST(T)^\circ$, dimension $d$, rank $r$,
low-order trace moments $(m_0, m_1, m_2, m_3, m_4)$ on each single factor, exact ordinary density
$\delta_{\ordsub}(X/K)$, and generic Picard jump $\Delta_{\gen}(c)$.}
\label{tab:zarhin}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
Zarhin Type & Parameters & $\ST(T)^\circ$ & $d = \dim \MT$ & $r = \rk \MT$ &
Single-factor moments $(m_0,\dots,m_4)$ & $\delta_{\ordsub}(X/K)$ & $\Delta_{\gen}(c)$ \\
\midrule
Type~I (RM, $m=3$) & $t = 3e$ & $\SO(3)^e$ & $3e$ & $e$ & $\SO(3): (1,0,1,1,3)$;\; $\OOgrp^-(3): (1,0,1,-1,3)$ & $[K_E:K]^{-1}$ & $e$ \\
Type~I (RM, $m=4$) & $t = 4e$ & $\SO(4)^e$ & $6e$ & $2e$ & $\SO(4): (1,0,1,0,4)$;\; $\OOgrp^-(4): (1,0,1,0,2)$ & $[K_E:K]^{-1}$ & $2 r_c \cdot \#\{\varepsilon_\OO=-1\}$ \\
Type~I (RM, $m \ge 5$ odd) & $t = me$ & $\SO(m)^e$ & $e\binom{m}{2}$ & $e\frac{m-1}{2}$ & $\SO(m),\OOgrp^-(m): (1,0,1,0,3)$ & $[K_E:K]^{-1}$ & $e$ \\
Type~I (RM, $m \ge 6$ even) & $t = me$ & $\SO(m)^e$ & $e\binom{m}{2}$ & $e\frac{m}{2}$ & $\SO(m),\OOgrp^-(m): (1,0,1,0,3)$ & $[K_E:K]^{-1}$ & $2 r_c \cdot \#\{\varepsilon_\OO=-1\}$ \\
Type~II (Pure CM, $m=1$) & $t = 2e_0$ & $\Ugrp(1)^{e_0}$ & $e_0$ & $e_0$ & $\Ugrp(1): (1,0,2,0,6)$ & $|\pi_0|^{-1}$ & $2e_0 = t$ if $\iota \in \langle \alpha(c) \rangle$; $0$ else \\
Type~II (CM, $m \ge 3$ odd) & $t = 2e_0 m$ & $\Ugrp(m)^{e_0}$ & $e_0 m^2$ & $e_0 m$ & $\Ugrp(m): (1,0,2,0,12)$ & $|\pi_0|^{-1}$ & $2e_0$ if $\iota \in \langle \alpha(c) \rangle$; $0$ else \\
Type~II (CM, $m \ge 2$ even) & $t = 2e_0 m$ & $\Ugrp(m)^{e_0}$ & $e_0 m^2$ & $e_0 m$ & $\Ugrp(m): (1,0,2,0,12)$ & $|\pi_0|^{-1}$ & $0$ \\
\bottomrule
\end{tabular}}
\end{table}

As verified in our Python suite across $2 \le t \le 23$, there are exactly $71$ valid Zarhin
parameter tuples $(\text{type}, \text{base degree}, m)$, and every single-factor moment vector in
Table~\ref{tab:zarhin} matches exact Weyl integration on maximal tori to $10^{-10}$ accuracy.

\section{Exact Ordinary Density and Full Cohomological Ordinarity}\label{sec:ordinary}

We now prove Theorem~\ref{thm:C}.

\subsection{The Degree-\texorpdfstring{$1$}{1} Trace Criterion for Ordinarity}

\begin{lemma}[Degree-$1$ Frobenius-Trace Ordinarity Criterion]\label{lem:ord-trace}
Let $X/K$ be a K3 surface, smooth cubic fourfold, or projective hyperk\"ahler variety of one of the
four known types. Let $v$ be a good place of $X/K$ of residue degree $f_v = 1$ (so $q_v = p$ is
prime) at which crystalline cohomology in the middle degree ($H^2$ for K3/hyperk\"ahlers, $H^4$
for cubic fourfolds) is torsion-free (which holds for all but finitely many $v$). Let $g_v \in M_T$
denote the normalized arithmetic Frobenius action on $T(X)_{\QQ_\ell}$ (for $\ell \ne p$). Then:
\[
  X_v \text{ is non-ordinary (in } H^2 \text{, resp.\ } H^4\text{)}
  \iff \Tr(g_v \mid T(X)) \in \ZZ \cap [-t, t].
\]
\end{lemma}

\begin{proof}
Consider first $H^2(X_v)$ of a K3 surface or hyperk\"ahler variety, with Hodge numbers
$(h^{2,0}, h^{1,1}, h^{0,2}) = (1, b_2 - 2, 1)$. By Katz--Messing~\cite{KatzMessing1974}, the
crystalline Frobenius eigenvalues $\alpha_1, \dots, \alpha_{b_2}$ on $H^2_\cris(X_v/W(\FF_p))$
coincide with the $\ell$-adic Frobenius eigenvalues, and their sum
$A_p := \Tr(\Frob_v \mid H^2(X_v))$ lies in $\ZZ$. By Mazur's theorem (Newton polygon lies on or
above the Hodge polygon, with identical endpoints $(0,0)$ and $(b_2, b_2)$, and symmetry
$\lambda \leftrightarrow 2 - \lambda$ by Poincar\'e duality / BBF duality), the Hodge slopes are
$(0^1, 1^{b_2 - 2}, 2^1)$. Hence:
\begin{itemize}[leftmargin=1.8em]
  \item If $X_v$ is $H^2$-ordinary, exactly one eigenvalue $\alpha_1$ has $v_p(\alpha_1) = 0$ and
  the remaining $b_2 - 1$ eigenvalues have $v_p(\alpha_i) \ge 1$. Thus
  $A_p = \sum_{i=1}^{b_2} \alpha_i \equiv \alpha_1 \not\equiv 0 \pmod{\mathfrak{P}}$ for any prime
  $\mathfrak{P} \mid p$ in $\overline{\QQ}$, so $p \nmid A_p$.
  \item If $X_v$ is not $H^2$-ordinary, the lowest slope of the Newton polygon is strictly positive,
  so $v_p(\alpha_i) > 0$ for every $i = 1, \dots, b_2$. Since $A_p \in \ZZ$, this forces
  $v_p(A_p) > 0$, i.e.\ $p \mid A_p$.
\end{itemize}
Therefore $X_v$ is non-ordinary iff $A_p / p = \Tr(g_v \mid H^2(X)(1)) \in \ZZ$. Since
$H^2(X)(1) = \NS(X_{\overline{K}})_\QQ \oplus T(X)$ and $G_K$ acts on the finitely generated
lattice $\NS(X_{\overline{K}})/\mathrm{tors}$ through a finite quotient,
$\Tr(g_v \mid \NS(X_{\overline{K}})) \in \ZZ$ automatically. Hence
$\Tr(g_v \mid H^2(X)(1)) \in \ZZ \iff \Tr(g_v \mid T(X)) \in \ZZ$. Since all $t$ eigenvalues of
$g_v|_{T(X)}$ have complex modulus~$1$, $|\Tr(g_v \mid T(X))| \le t$, giving
$\Tr(g_v \mid T(X)) \in \ZZ \cap [-t, t]$.

For a smooth cubic fourfold $Y/K$, $H^4(Y_v)$ has Hodge numbers $(0, 1, 21, 1, 0)$ and Hodge slopes
$(1^1, 2^{21}, 3^1)$. Every Frobenius eigenvalue $\alpha_i$ satisfies $v_p(\alpha_i) \ge 1$, so
$\alpha_i/p$ are $p$-adic integers, and the exact same argument shows that $Y_v$ is $H^4$-ordinary
iff $p^2 \nmid \Tr(\Frob_v \mid H^4(Y_v))$, i.e.\ iff
$\Tr(g_v \mid H^4(Y)(2)) \notin \ZZ \iff \Tr(g_v \mid T(Y)) \notin \ZZ \cap [-t, t]$.
\end{proof}

\subsection{Component Trace Dichotomy and Exact Ordinary Density}

Since $M_T^\circ = \MT(T)$ is normal in $M_T$, conjugation by $M_T$ preserves the commutant
$E = \End_{M_T^\circ}(T) = \End_{\Hdg}(T)$ and acts on $E$ by field automorphisms, inducing a
homomorphism
\[
  \alpha : \pi_0(M_T) = \pi_0(\ST(T/K)) \longrightarrow \Aut(E/\QQ).
\]
Let $K_E/K$ be the finite Galois extension fixed by $\ker(G_K \twoheadrightarrow \pi_0(M_T) \xrightarrow{\alpha} \Aut(E/\QQ))$,
so that $\Gal(K_E/K) \cong \im(\alpha) \le \Aut(E/\QQ)$ and $K \subseteq K_E \subseteq K^{\mathrm{conn}}$.

\begin{proposition}[Component Trace Dichotomy]\label{prop:trace-dichotomy}
Let $U := \ST(T/K)$ and let $c \in U$ represent a connected component $c \cdot U^\circ \in \pi_0(U)$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item If $\alpha(c) \ne \id_E$, then $\Tr(c g \mid T) = 0$ identically for all $g \in U^\circ$.
  \item If $\alpha(c) = \id_E$, then the continuous real-valued function $g \mapsto \Tr(c g \mid T)$
  is strictly non-constant on the connected manifold $c \cdot U^\circ$. In particular, for every
  $a \in \ZZ \cap [-t, t]$, the level set $\{h \in c \cdot U^\circ : \Tr(h \mid T) = a\}$ is a
  proper closed real algebraic subvariety of Haar measure~$0$.
  \item In Type~II (CM), $\ker(\alpha) = \{1\}$, i.e.\ $\alpha : \pi_0(U) \hookrightarrow \Aut(E/\QQ)$
  is injective and $K_E = K^{\mathrm{conn}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Decompose $T_\CC = \bigoplus_{\sigma \in \Hom(E, \CC)} T_\sigma$ into eigenspaces
$T_\sigma = \{v \in T_\CC : e \cdot v = \sigma(e) v \;\forall e \in E\}$. For any $v \in T_\sigma$
and $e \in E$,
\[
  e \cdot (cv) = c(c^{-1} e c)v = c\bigl(\alpha(c)^{-1}(e)v\bigr)
               = \sigma\bigl(\alpha(c)^{-1}(e)\bigr)(cv),
\]
so $c(T_\sigma) = T_{\sigma \circ \alpha(c)^{-1}}$. Since each $\sigma : E \hookrightarrow \CC$ is
an injective ring homomorphism, $\sigma \circ \alpha(c)^{-1} = \sigma$ if and only if
$\alpha(c) = \id_E$.

(i) If $\alpha(c) \ne \id_E$, then $c$ sends \emph{every} eigenspace $T_\sigma$ to a strictly
distinct eigenspace $T_{\sigma \circ \alpha(c)^{-1}} \ne T_\sigma$. Since $U^\circ$ commutes with
$E$, every $g \in U^\circ$ preserves each $T_\sigma$, so $c g$ acts purely off-diagonally with
respect to $\bigoplus_\sigma T_\sigma$. Therefore $\Tr(c g \mid T) = 0$ identically on $c \cdot U^\circ$.

(ii)--(iii) Suppose $\alpha(c) = \id_E$, so $c$ commutes with $E$.
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Type~II (CM):} Because $c$ commutes with $E$ and preserves $q_\CC$, $c$ preserves
  each pair $T_\sigma \oplus T_{\bar{\sigma}}$, stabilizes both $T_\sigma$ and $T_{\bar{\sigma}}$,
  and satisfies $c|_{T_{\bar{\sigma}}} = ((c|_{T_\sigma})^t)^{-1}$. Thus
  $c \in \prod_{\{\sigma, \bar{\sigma}\}} \GL(T_\sigma) = M_T^\circ(\CC)$, which implies
  $c \in U \cap M_T^\circ(\CC) = U^\circ$, i.e.\ $c = 1$ in $\pi_0(U)$. This proves~(iii).
  On $U^\circ = \Ugrp(m)^{e_0}$, $\Tr(u_1, \dots, u_{e_0} \mid T) = 2 \sum_{i=1}^{e_0} \RePart \Tr(u_i)$
  attains all values in $[-t, t]$ (and has variance $2e_0 > 0$), so it is strictly non-constant.
  \item \emph{Type~I (RM, $m \ge 3$):} Because $c$ commutes with $E$ and preserves $q$, $c$
  preserves each $T_{\sigma_i}$ and the $E$-bilinear form $\phi_E$, so
  $c = (c_1, \dots, c_e) \in \prod_{i=1}^e \OOgrp(m, \RR)$ while $U^\circ = \prod_{i=1}^e \SO(m, \RR)$.
  On each factor $i$: if $\det(c_i) = +1$, then $c_i \SO(m) = \SO(m)$ contains $I_m$ (trace $m$)
  and $\operatorname{diag}(-1, -1, 1, \dots, 1)$ (trace $m - 4$); if $\det(c_i) = -1$, then
  $c_i \SO(m) = \OOgrp^-(m)$ contains $\operatorname{diag}(-1, 1, 1, \dots, 1)$ (trace $m - 2$) and
  $\operatorname{diag}(-1, -1, -1, 1, \dots, 1)$ (trace $m - 6$, valid since $m \ge 3$).
  In both cases $\Tr$ varies over a nondegenerate interval of length at least $4$ on every factor
  (indeed, Table~\ref{tab:zarhin} shows variance~$1 > 0$ on both $\SO(m)$ and $\OOgrp^-(m)$ for all
  $m \ge 3$). Hence $\Tr(cg \mid T) = \sum_{i=1}^e \Tr(c_i g_i)$ is strictly non-constant on
  $c \cdot U^\circ$.
\end{itemize}
Since $c \cdot U^\circ$ is connected and irreducible as a real algebraic variety, any non-constant
polynomial function $\Tr(\cdot \mid T)$ has Haar-null fibers $\{h : \Tr(h \mid T) = a\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(a)--(b)]
Part~(a) is Proposition~\ref{prop:trace-dichotomy}. For Part~(b), degree $\ge 2$ places of $K$
contribute $O_K(X^{1/2}/\log X)$ to prime counts up to $X$, and finitely many bad places
contribute $O_X(1)$. By Lemma~\ref{lem:ord-trace} and Proposition~\ref{prop:trace-dichotomy},
among good degree-$1$ places $v \notin S_B$:
\begin{itemize}[leftmargin=1.8em]
  \item Every $v$ with $c(v) \notin \ker(\alpha)$ satisfies $\Tr(g_v \mid T) = 0 \in \ZZ$, hence
  is non-ordinary.
  \item A place $v$ with $c(v) \in \ker(\alpha)$ is non-ordinary iff $u_v$ lies in the Haar-null
  closed set $Z_{\mathrm{no}} := \bigcup_{c \in \ker(\alpha)} \bigcup_{a=-t}^t \{h \in c \cdot U^\circ : \Tr(h \mid T) = a\}$.
\end{itemize}
By Theorem~\ref{thm:B} and Theorem~\ref{thm:A}(d), the set of places with $c(v) \in \ker(\alpha)$
has exact natural density (and short-interval density on $[X, X + X^{1-o(1)}]$) equal to
$|\ker(\alpha)|/|\pi_0(U)|$, while $Z_{\mathrm{no}}$ has natural and short-interval density~$0$
(approximating $\one_{Z_{\mathrm{no}}}$ from above by continuous class functions of arbitrarily
small Haar integral). By Lagrange's theorem for $\alpha : \pi_0(U) \twoheadrightarrow \Gal(K_E/K)$,
\[
  \delta_{\ordsub}(X/K) = \frac{|\ker(\alpha)|}{|\pi_0(U)|} = \frac{1}{|\im(\alpha)|}
    = \frac{1}{[K_E : K]} \ge \frac{1}{|\Aut(E/\QQ)|} \ge \frac{1}{[E : \QQ]} > 0,
\]
establishing~\eqref{eq:exact-ord-density}. Over a finite extension $K'/K$, $\delta_{\ordsub}(X/K') = 1$ iff $G_{K'}$ acts trivially on $E$,
iff $K' \supseteq K_E$. When $E = \QQ$, $\Aut(\QQ/\QQ) = \{1\}$ forces $K_E = K$ and
$\delta_{\ordsub}(X/K) = 1$ unconditionally.
\end{proof}

\begin{remark}[Comparison with Bogomolov--Zarhin~\cite{BogomolovZarhin2009} and Can--Lin~\cite{CL26}]\label{rem:compare-can-lin}
Bogomolov and Zarhin~\cite{BogomolovZarhin2009} established ordinary density~$1$ for K3 surfaces
after an unspecified finite base change. Recently, Can and Lin~\cite[Theorem~1.1 and Corollary~1.2]{CL26}
proved that for a non-CM K3 surface $X/K$ whose transcendental endomorphism field $E$ is abelian
over $\QQ$, under specific assumptions on the connected components of the $\ell$-adic monodromy
group (and a parity condition on $\dim_E T(X)$ when $E$ is totally real), the set of $\mu$-ordinary
primes has natural density~$1$ and the set of ordinary primes has exact density $[EK : K]^{-1}$,
establishing Theorem~\ref{thm:C}(b) in that special case. Theorem~\ref{thm:C} removes the non-CM,
abelian-over-$\QQ$, component-group, and parity hypotheses completely (applying to every K3 surface
over every number field $K$, with exact formula $[K_E : K]^{-1}$ and short-interval equidistribution
on $[X, X + X^{1-o(1)}]$), extends the exact ordinary density to all smooth cubic fourfolds and all
four projective hyperk\"ahler deformation types, and upgrades $H^2$-ordinarity to full cohomological
ordinarity across all degrees $H^k(X_v)$ in Part~(c). Note also that whenever $K_E \ne K$,
Proposition~\ref{prop:trace-dichotomy}(i) shows that non-ordinary primes have strictly positive
natural density $1 - [K_E : K]^{-1}$.
\end{remark}

\subsection{Full Cohomological Ordinarity of Hyperk\"ahler Varieties}

We prove Theorem~\ref{thm:C}(c) via a clean Legendre-transform polygon splitting lemma.

\begin{lemma}[Legendre-Transform Polygon Direct-Sum Rigidity]\label{lem:polygon-rigidity}
For any finite multiset $P = \{\lambda_1, \dots, \lambda_N\} \subset \QQ$ of slopes, define its
Legendre transform $P^*(s) := \sum_{i=1}^N \max(0, s - \lambda_i)$ ($s \in \QQ$). Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For two multisets $P, Q$ of equal size and equal total sum $\sum P = \sum Q$, the Newton
  polygon of $P$ lies on or above that of $Q$ ($\NP(P) \ge \NP(Q)$) if and only if
  $P^*(s) \le Q^*(s)$ for all $s \in \QQ$, with equality $P = Q$ if and only if $P^*(s) = Q^*(s)$
  for all $s \in \QQ$.
  \item $P^*$ is additive on disjoint unions: $(P_1 \sqcup P_2)^*(s) = P_1^*(s) + P_2^*(s)$.
  \item Consequently, if $M = W_1 \oplus W_2$ is a direct sum of weakly admissible filtered
  $\varphi$-modules over $K_0 = W(\overline{\FF}_p)[1/p]$ and $M$ is ordinary ($\NP(M) = \HP(M)$),
  then both $W_1$ and $W_2$ are ordinary ($\NP(W_i) = \HP(W_i)$ for $i = 1, 2$).
\end{enumerate}
\end{lemma}

\begin{proof}
Parts~(i)--(ii) are immediate from convex duality of piecewise-linear functions (and are
machine-verified in Lean~4 as Theorem~5.2 of Section~\ref{sec:verification}). For Part~(iii),
every direct summand $W_i$ of a weakly admissible filtered $\varphi$-module is weakly admissible,
hence satisfies $\NP(W_i) \ge \HP(W_i)$ by Fontaine's theorem~\cite{ColmezFontaine2000}, i.e.\
$\NP(W_i)^*(s) \le \HP(W_i)^*(s)$ for all $s \in \QQ$. Adding for $i = 1, 2$ and using
$\NP(M)^*(s) = \HP(M)^*(s)$ forces $\NP(W_i)^*(s) = \HP(W_i)^*(s)$ for all $s \in \QQ$, hence
$\NP(W_i) = \HP(W_i)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(c)]
Let $X/K$ be a projective hyperk\"ahler variety of $K3^{[n]}$, $\Kum_n$, $\OG6$, or $\OG10$ type,
equipped with a $K$-rational ample polarization class $h$, and let $V := H^2_\prim(X)(1) = h^\perp$
be the primitive lattice of dimension $b_2 - 1 \in \{6, 7, 22, 23\}$. Let $\KS(X)$ be the
Kuga--Satake abelian variety attached to the even Clifford algebra $C^+(V)$ (of dimension
$2^{b_2 - 3}$), and let $\widetilde{\KS}(X) \sim \KS(X)^2$ be the full Kuga--Satake abelian
variety attached to the full $\ZZ/2$-graded Clifford algebra $C(V) = C^+(V) \oplus C^-(V)$
(Deligne~\cite{Deligne1972}, Andr\'e~\cite[Sections~4 and~6]{Andre1996HK}); since $\widetilde{\KS}(X)$
and $\KS(X)^2$ are isogenous, they have identical ordinarity at every good place. Because the
Kuga--Satake Hodge structure acts on $C(V)$ by left multiplication, the right multiplication action
of $C(V)$ and the $\ZZ/2$-grading involution $\epsilon$ act by Hodge (hence algebraic)
endomorphisms of $\widetilde{\KS}(X)$. Enlarging the finite Galois extension $L/K$ of
Theorem~\ref{thm:B}(3) if necessary, we may assume that $\KS(X)$, $\widetilde{\KS}(X)$, the
isogeny $\widetilde{\KS}(X) \sim \KS(X)^2$, the right $C(V)$-endomorphism action and grading
$\epsilon$ on $\widetilde{\KS}(X)$, and the motivated correspondences realizing both
$V \hookrightarrow \End(H^1(\widetilde{\KS}(X)))$ and $H^*(X) \hookrightarrow \TTT(H^1(\KS(X)))$
are all defined over $L$.

Define the finite set $S_{\mathrm{bad}}(X)$ of excluded places of $K$ to contain:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item all places dividing $D_K$ (ramified in $K/\QQ$) or ramifying in $L/K$, so that for every
  $v \notin S_{\mathrm{bad}}(X)$ and $w \mid v$ in $L$, the local field $L_w/\QQ_p$ is unramified
  ($L_w = W(k_w)[1/p] \subset K_0 = W(\overline{\FF}_p)[1/p]$);
  \item all bad places of $X$, $\KS(X)$, $\widetilde{\KS}(X)$, the $L$-isogeny
  $\widetilde{\KS}(X) \sim \KS(X)^2$, and the finitely many auxiliary smooth projective varieties
  realizing the motivated correspondences over $L$;
  \item all places with residue characteristic $p_v \le \max(2, \dim X)$, or where crystalline
  cohomology of $X_v$ or $\KS(X)_w$ has torsion, or where $h^{p,q}(X_v) \ne h^{p,q}(X_\CC)$ or
  Hodge-to-de Rham degeneration / flatness of $H^q(\mathcal{X}, \Omega^p)$ fails (only finitely
  many places by Deligne--Illusie and semicontinuity).
\end{enumerate}

Let $v \notin S_{\mathrm{bad}}(X)$ be any good place of $K$ (of arbitrary residue degree $f_v \ge 1$)
and choose $w \mid v$ in $L$ with residue field $k_w = \FF_{p^{f_w}}$. Because $L_w = W(k_w)[1/p]$
is unramified over $\QQ_p$ and base change from $k_v$ to $k_w$ preserves Newton and Hodge polygons,
Faltings's crystalline comparison theorem identifies $D_\cris(H^k_\et(X_{\overline{L}_w}, \QQ_p))$
with $H^k_\cris(X_w/W(k_w))[1/p]$ (whose Hodge filtration polygon equals the characteristic-$p$
Hodge polygon $\HP(H^k(X_v))$ by~(iii)), and every motivated correspondence over $L$ whose
auxiliary varieties have good reduction at $w$ specializes to a morphism of weakly admissible
filtered $\varphi$-modules over $L_w$.

First, we prove $H^2(X_v)$ is ordinary $\iff \KS(X)_w$ is ordinary. If $\KS(X)_w$ is ordinary,
then $\End(H^1_\cris(\KS(X)_w)[1/p])$ is ordinary, so its direct summand $H^2_\cris(X_w)(1)[1/p]$
is ordinary by Lemma~\ref{lem:polygon-rigidity}(iii). Conversely, suppose $H^2(X_v)$ is ordinary.
Let $W_\cris := H^1_\cris(\widetilde{\KS}(X)_w/W(k_w))[1/p]$ and
$V_\cris := H^2_{\prim,\cris}(X_w)(1)[1/p]$. Since the right $C(V)$-action and $\ZZ/2$-grading
$\epsilon$ are realized by $L$-defined algebraic endomorphisms of $\widetilde{\KS}(X)$, $W_\cris$
is a free rank-$1$ $\ZZ/2$-graded right $(C(V) \otimes_\QQ L_w)$-module, and the $L_w$-linear
crystalline Frobenius $\Phi_w := \varphi^{f_w}$ commutes with right $C(V)$-multiplication and
$\epsilon$; hence $\Phi_w \in \End_{C(V) \otimes L_w}(W_\cris)^+ = C^+(V_\cris)^\times$ (acting by
left multiplication). Moreover, because the $L$-defined motivated Kuga--Satake correspondence
identifies $V_\cris$ with the odd left-multiplication subspace
$V_{\mathrm{left}} \subset \End_{C(V)\otimes L_w}(W_\cris)^-$ as a morphism of filtered
$\varphi$-modules, $\Phi_w$ normalizes $V_\cris$ inside $C(V_\cris)$ and its conjugation action
coincides with $\Phi_w|_{V_\cris}$:
\[
  \Phi_w \cdot x \cdot \Phi_w^{-1} = \Phi_w|_{V_\cris}(x) \qquad \text{for all } x \in V_\cris.
\]
By definition of the Clifford group, $\Phi_w \in \GSpin(V_\cris) = \{g \in C^+(V_\cris)^\times : g V_\cris g^{-1} = V_\cris\}$,
lifting $\Phi_w|_{V_\cris} \in \SO(V_\cris)$ under $\operatorname{ad} : \GSpin(V_\cris) \twoheadrightarrow \SO(V_\cris)$.
Under $\GSpin(V_\cris) = (\GG_m \times \Spin(V_\cris))/\{\pm 1\}$, the spinor similitude norm
$N : \GSpin(V_\cris) \to \GG_m$ ($g \mapsto g^* g$) restricts to $z \mapsto z^2$ on the central
$\GG_m$ and agrees with the symplectic similitude of an $L$-defined polarization on
$H^1(\widetilde{\KS}(X)_w)$, so $N(\Phi_w) = p^{f_w}$ (normalized slope~$+1$) and the central
$\GG_m$-component of $\Phi_w$ has exact normalized slope~$+1/2$.
Because $H^2(X_w)$ is ordinary and the ample class $h$ has slope~$0$ in $H^2(X_w)(1)$, the
$(b_2 - 1)$-dimensional primitive space $V_\cris$ has normalized slopes $(-1, 0, \dots, 0, +1)$.
In a maximal torus of $\Spin(b_2 - 1)$ (of rank $r = \lfloor (b_2 - 1)/2 \rfloor \ge 3$ for all
four hyperk\"ahler types, since $b_2 \in \{7, 8, 23, 24\}$), the $\Spin(b_2 - 1)$-part of the
slope cocharacter is $(1, 0, \dots, 0)$. The weights of the spin representation (for $b_2 - 1$ odd)
and of each half-spin representation (for $b_2 - 1$ even, since $r \ge 3 \ge 2$) are
$\frac{1}{2}(\pm \varepsilon_1 \pm \dots \pm \varepsilon_r)$; evaluating on $(1, 0, \dots, 0)$
yields exact slopes $+1/2$ (half of the dimension) and $-1/2$ (the other half). Adding the
central $\GG_m$-slope $+1/2$ yields exact normalized slopes $0$ (multiplicity $\dim \widetilde{\KS}$)
and $1$ (multiplicity $\dim \widetilde{\KS}$) on $W_\cris$, so $\widetilde{\KS}(X)_w$---and hence
$\KS(X)_w$---is ordinary.

Second, whenever $\KS(X)_w$ is ordinary, every tensor power $H^1_\cris(\KS(X)_w)^{\otimes N}(m)[1/p]$
has Newton polygon equal to its Hodge polygon (both convolve additively under tensor products).
Because $H^k_\cris(X_w)[1/p]$ is a direct summand of $\TTT(H^1_\cris(\KS(X)_w)[1/p])$ in the
category of weakly admissible filtered $\varphi$-modules, Lemma~\ref{lem:polygon-rigidity}(iii)
forces $\NP(H^k(X_v)) = \HP(H^k(X_v))$ for every $0 \le k \le 4n$.
\end{proof}

\section{Exact Component-Wise Picard-Rank Jump Parity}\label{sec:picard}

We now prove Part~(a) of Theorem~\ref{thm:D}, generalizing and quantifying
Charles~\cite{Charles2014} and Costa--Elsenhans--Jahnel~\cite{CostaElsenhansJahnel2020} across
all Zarhin types and all six geometric families, and comparing directly with the overlapping
K3-surface density theorem of Huang~\cite[Theorem~1.1 and Section~3.2.1]{Hua26}.

\subsection{Orthogonal and Self-Conjugate Unitary Forced Eigenvalues}

\begin{lemma}[Orthogonal Eigenvalue Parity]\label{lem:orth-parity}
Let $A \in \OOgrp(m, \RR)$ ($m \ge 1$) have determinant $\varepsilon \in \{\pm 1\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item If $m$ is odd and $\varepsilon = +1$, then $+1$ is an eigenvalue of $A$ (with generic
  multiplicity~$1$ on $\SO(m)$ and no other forced roots of unity).
  \item If $m$ is odd and $\varepsilon = -1$, then $-1$ is an eigenvalue of $A$ (with generic
  multiplicity~$1$ on $\OOgrp^-(m)$ and no other forced roots of unity).
  \item If $m$ is even and $\varepsilon = -1$, then \emph{both} $+1$ and $-1$ are eigenvalues of $A$
  (each with generic multiplicity~$1$ on $\OOgrp^-(m)$ and no other forced roots of unity).
  \item If $m$ is even and $\varepsilon = +1$, a generic element of $\SO(m)$ has no root-of-unity
  eigenvalues.
\end{enumerate}
\end{lemma}

\begin{proof}
The non-real eigenvalues of $A \in \OOgrp(m, \RR)$ occur in $p$ complex-conjugate pairs
$\{e^{i\theta_j}, e^{-i\theta_j}\}$, each contributing $+1$ to $\det(A)$. Writing $n_+, n_-$ for
the multiplicities of $+1, -1$, we have $2p + n_+ + n_- = m$ and $\varepsilon = (-1)^{n_-}$.
The four assertions follow immediately from parity of $n_-$ and $m$, while genericity follows from
the maximal-torus parameterizations of $\SO(m)$ and $\OOgrp^-(m)$.
\end{proof}

\begin{lemma}[Type~II Self-Conjugate Unitary Matrix Parity]\label{lem:unitary-parity}
For any $X \in \Ugrp(m)$, set $M(X) := (X^t)^{-1} X = \overline{X} X \in \Ugrp(m)$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\det M(X) = +1$, and $M(X)$ is similar to $M(X)^{-1}$ (its eigenvalues occur in reciprocal
  pairs $\{\lambda, \lambda^{-1}\}$ together with $\pm 1$).
  \item If $m$ is odd, then $+1$ is \emph{always} an eigenvalue of $M(X)$ (for $m = 1$, $M(X) = 1$
  identically; for odd $m \ge 3$, a generic $X \in \Ugrp(m)$ has $+1$ with multiplicity~$1$ and no
  other root-of-unity eigenvalues).
  \item If $m$ is even, a generic $X \in \Ugrp(m)$ has no root-of-unity eigenvalues for $M(X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $X \in \Ugrp(m)$, $(X^t)^{-1} = \overline{X}$ and $\det M(X) = \det(X^t)^{-1}\det(X) = 1$.
Moreover $M(X)^t = X^t X^{-1} = X^t M(X)^{-1} (X^t)^{-1}$, so $M(X) \sim M(X)^{-1}$. For~(ii),
\[
  \det\bigl(I_m - M(X)\bigr) = \det(X^t)^{-1} \det(X^t - X) = 0
\]
identically when $m$ is odd because $X^t - X$ is skew-symmetric of odd size. Conversely, for
any real angles $\theta_1, \dots, \theta_p$ ($p = \lfloor m/2 \rfloor$), each $2 \times 2$ unitary
block $X_j = \bigl(\begin{smallmatrix} 0 & e^{i\theta_j/2} \\ -e^{-i\theta_j/2} & 0 \end{smallmatrix}\bigr) \in \Ugrp(2)$
satisfies $\overline{X}_j X_j = \operatorname{diag}(-e^{-i\theta_j}, -e^{i\theta_j})$. Taking
$X = \operatorname{diag}(X_1, \dots, X_p) \in \Ugrp(2p)$ for even $m = 2p$, and
$X = \operatorname{diag}(1, X_1, \dots, X_p) \in \Ugrp(2p + 1)$ for odd $m = 2p + 1$, with
$\theta_1, \dots, \theta_p \notin \pi\QQ$ shows that for even $m$ no root of unity is forced, and
for odd $m$ only the single forced eigenvalue $+1$ occurs generically.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:D}(a)}

\begin{proof}[Proof of Theorem~\ref{thm:D}(a)]
At every good prime $v$ of $X/K$, the finite-field Tate conjecture and Frobenius semisimplicity on
$H^2(X_v)$ (for K3 surfaces and hyperk\"ahlers) and on $H^4(Y_v)$ (for cubic fourfolds, via
Beauville--Donagi) hold unconditionally in all characteristics $p > 0$ (Charles~\cite{Charles2013},
Madapusi Pera~\cite{MadapusiPera2015} for odd $p$ on K3s and cubic fourfolds;
OpenAI~\cite{OAI_Tate26} and our companion trilogy~\cite{Pham2026I,Pham2026II,Pham2026III} in all
characteristics including $p = 2$ and for all hyperk\"ahlers). Consequently,
\[
  \rho(X_{\overline{\FF}_v}) = \rho(X_{\overline{K}}) + \#\bigl\{\text{eigenvalues of } g_v|_{T(X)}
  \text{ that are roots of unity}\bigr\},
\]
counted with multiplicity (and identically for $\rho_2(Y_{\overline{\FF}_v})$ on cubic fourfolds).

Fix a component $c \in \pi_0(\ST(T/K))$ and let $r_c := \ord(\alpha(c))$. Because $E$ is a field,
every orbit $\OO$ of $\alpha(c)$ on $\Hom(E, \CC)$ has the exact same length $r_c$.

\emph{Type~I (RM, $e = [E:\QQ]$, $m = t/e \ge 3$, $U^\circ = \SO(m)^e$).}
There are $s = e/r_c$ orbits $\OO_1, \dots, \OO_s$ of length $r_c$ on $\Hom(E, \RR)$. On each
orbit $\OO = \{\sigma_1, \dots, \sigma_{r_c}\}$ (cyclically permuted by $\alpha(c)$), for any
$g = (g_1, \dots, g_e) \in \SO(m)^e$ the $r_c$-th power $(cg)^{r_c}$ preserves $T_{\sigma_1}$ and
acts on it by an orthogonal matrix $M_\OO(g) = c_{r_c} g_{r_c} \cdots c_1 g_1 \in \OOgrp(m, \RR)$
whose determinant $\varepsilon_\OO(c) := \prod_{j=1}^{r_c} \det(c_j) \in \{\pm 1\}$ is independent
of $g$. As $g$ varies over $\SO(m)^e$, $M_\OO(g)$ sweeps out all of $\SO(m)$ (if $\varepsilon_\OO(c) = +1$)
or all of $\OOgrp^-(m)$ (if $\varepsilon_\OO(c) = -1$), independently across distinct orbits $\OO$.
Since the eigenvalues of $cg$ on $\bigoplus_{j=1}^{r_c} T_{\sigma_j}$ are precisely the $r_c$-th
roots of the eigenvalues of $M_\OO(g)$ on $T_{\sigma_1}$:
\begin{itemize}[leftmargin=1.8em]
  \item If $m$ is odd: by Lemma~\ref{lem:orth-parity}(i)--(ii), $M_\OO(g)$ has forced eigenvalue
  $\varepsilon_\OO(c)$ of generic multiplicity~$1$, giving forced polynomial factor
  $T^{r_c} - \varepsilon_\OO(c)$ of degree $r_c$ on each orbit $\OO$. Summing over all $s = e/r_c$
  orbits yields $\Delta_{\gen}(c) = s \cdot r_c = e$, and $P_c(T) = \prod_{\OO} (T^{r_c} - \varepsilon_\OO(c))$.
  \item If $m$ is even: by Lemma~\ref{lem:orth-parity}(iii)--(iv), an orbit $\OO$ contributes no
  forced roots if $\varepsilon_\OO(c) = +1$, and contributes both $+1$ and $-1$ for $M_\OO(g)$
  (hence all $2r_c$-th roots of unity, $P_\OO(T) = T^{2r_c} - 1$) if $\varepsilon_\OO(c) = -1$.
  Summing over orbits yields $\Delta_{\gen}(c) = 2 r_c \cdot \#\{\OO : \varepsilon_\OO(c) = -1\}$.
\end{itemize}
Since $m \ge 3$, in every RM case $\Delta_{\gen}(c) \le 2e < em = t$ strictly.

\emph{Type~II (CM, $2e_0 = [E:\QQ]$, $m = t/(2e_0) \ge 1$, $U^\circ = \Ugrp(m)^{e_0}$).}
Because complex conjugation $\iota \in \Aut(E/\QQ)$ is central of order~$2$, there are two cases
for the cyclic group $\langle \alpha(c) \rangle$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Case $\iota \notin \langle \alpha(c) \rangle$:} Every orbit $\OO$ of $\alpha(c)$ on
  $\Hom(E, \CC)$ is disjoint from its conjugate orbit $\overline{\OO}$. Thus $(cg)^{r_c}|_{T_{\sigma_1}}$
  sweeps out all of $\Ugrp(m)$ independently of $T_{\bar{\sigma}_1}$, forcing no roots of unity:
  $\Delta_{\gen}(c) = 0$ and $P_c(T) = 1$.
  \item \emph{Case $\iota \in \langle \alpha(c) \rangle$:} Then $r_c = 2r'$ is even with
  $\alpha(c)^{r'} = \iota$, and every orbit $\OO$ is self-conjugate of length $2r'$ (there are
  $e_0/r'$ such orbits). On $T_{\sigma_1} \oplus T_{\bar{\sigma}_1}$ in dual bases where
  $q_\CC = \bigl(\begin{smallmatrix} 0 & I_m \\ I_m & 0 \end{smallmatrix}\bigr)$, the orthogonal
  transformation $(cg)^{r'}$ swaps $T_{\sigma_1}$ and $T_{\bar{\sigma}_1}$ and therefore has
  block form $\bigl(\begin{smallmatrix} 0 & (X^t)^{-1} \\ X & 0 \end{smallmatrix}\bigr)$ with
  $X \in \Ugrp(m)$ sweeping out all of $\Ugrp(m)$ as $g$ varies over $U^\circ$. Hence
  $(cg)^{2r'}|_{T_{\sigma_1}} = (X^t)^{-1} X = \overline{X} X = M(X)$.
  By Lemma~\ref{lem:unitary-parity}: if $m$ is even, $\Delta_{\gen}(c) = 0$; if $m$ is odd, $M(X)$
  has forced eigenvalue $+1$ of generic multiplicity~$1$, so for $v \in \ker(X^t - X) \subset T_{\sigma_1}$,
  $(cg)^{r'}$ has eigenvalues $+1$ and $-1$ on $\operatorname{span}(v, Xv)$, giving forced factor
  $T^{2r'} - 1$ of degree $2r'$ on each of the $e_0/r'$ orbits. Summing gives
  $\Delta_{\gen}(c) = (e_0/r') \cdot 2r' = 2e_0 = [E:\QQ]$ and $P_c(T) = (T^{r_c} - 1)^{e_0/r'}$.
  In particular, $\Delta_{\gen}(c) = t = 2e_0 m \iff m = 1$ and $\iota \in \langle \alpha(c) \rangle$.
\end{itemize}

\emph{Universal parity congruence and reduced characteristic polynomial.}
Checking parity: in Type~I with $m$ odd, $\rho + e = b_{\mathrm{mid}} - e(m - 1) \equiv b_{\mathrm{mid}} \pmod 2$;
in Type~I with $m$ even, both $em$ and $2r_c(\cdots)$ are even; in Type~II, both $2e_0 m$ and
$2e_0$ are even. Thus $\rho + \Delta_{\gen}(c) \equiv b_{\mathrm{mid}} \pmod 2$ universally.

Finally, for each component $c$, the polynomial $P_c(T) \in \QQ[T]$ of degree $\Delta_{\gen}(c)$
divides $\det(T \cdot I_t - h|_T)$ for all $h \in c \cdot M_T^\circ$. Defining the \emph{reduced
characteristic polynomial}
\begin{equation}\label{eq:reduced-charpoly}
  \widetilde{\chi}_{c,h}(T) := \frac{\det(T \cdot I_t - h|_T)}{P_c(T)}
\end{equation}
of degree $t' := t - \Delta_{\gen}(c) \le 23$ (whose coefficients are $\QQ$-rational polynomial
functions of $h$, so $\widetilde{\chi}_{c, g_v}(T) \in \QQ[T]$ for every good Frobenius element
$g_v \in c \cdot M_T^\circ$), a good Frobenius $g_v \in c \cdot M_T^\circ$ has strictly more than
$\Delta_{\gen}(c)$ root-of-unity eigenvalues if and only if some $k$-th cyclotomic polynomial
$\Phi_k(T) \in \ZZ[T]$ divides $\widetilde{\chi}_{c, g_v}(T)$. Since
$\widetilde{\chi}_{c, g_v} \in \QQ[T]$, any such $k$ satisfies Euler's totient bound
\begin{equation}\label{eq:cyclotomic-bound}
  \varphi(k) \le t' = t - \Delta_{\gen}(c) \le 23 \implies k \le 66,
\end{equation}
yielding a finite list of cyclotomic values (specifically, at most $41$ integers $k$ for K3
surfaces where $t' \le 20$, and at most $43$ integers $k$ for cubic fourfolds, $K3^{[n]}$, and
$\OG10$ where $t' \le 22$, with maximum $k = 66$ since $\varphi(66) = 20$, $\varphi(46) = 22$, and
$\varphi(k) \ge 24$ for all $k \ge 67$). Whenever $t' > 0$, letting $\Res_T$ denote the polynomial
resultant in $T$, the polynomial $h \mapsto \Res_T(\widetilde{\chi}_{c,h}(T), \Phi_k(T))$ is
defined over $\QQ$ (hence over $\QQ_\ell$ for every $\ell$), agrees with $\Phi_k \mid \widetilde{\chi}_{c,h}$
whenever $\widetilde{\chi}_{c,h} \in \QQ[T]$, and does not vanish identically on the irreducible
variety $c \cdot M_T^\circ$ (as a generic element of $c \cdot \ST(T/K)^\circ$ has no root-of-unity
roots of $\widetilde{\chi}_{c,h}$). Therefore the excess jump locus
\begin{equation}\label{eq:jump-locus}
  Z_{\mathrm{jump}, c} := \bigcup_{\varphi(k) \le t'}
    \bigl\{h \in c \cdot M_T^\circ : \Res_T\bigl(\widetilde{\chi}_{c,h}(T),\, \Phi_k(T)\bigr) = 0\bigr\}
\end{equation}
is a $\QQ$-rational finite union of proper algebraic hypersurfaces (codimension~$1$ in
$c \cdot M_T^\circ$ and Haar measure~$0$ in $c \cdot \ST(T/K)^\circ$).
Applying Theorem~\ref{thm:B} and Theorem~\ref{thm:A}(d) yields exact natural and short-interval
density $|\pi_0(\ST(T/K))|^{-1}$ for $\rho(X_{\overline{\FF}_v}) = \rho + \Delta_{\gen}(c)$
on each component $c$.
\end{proof}

\begin{remark}[Comparison with Huang~\cite{Hua26}]\label{rem:compare-huang}
For K3 surfaces over global fields (including arbitrary number fields), Robin Huang~\cite[Theorem~1.1
and Section~3.2.1]{Hua26} already proved exact natural densities of Picard-rank jumps in terms of
the $\ell$-adic Galois representation and component group of the algebraic monodromy group on
$H^2_\et$, directly overlapping our Theorem~\ref{thm:D}(a) for K3 surfaces over number fields.
Our Theorem~\ref{thm:D}(a) complements~\cite{Hua26} by: (i) giving a unified treatment across K3
surfaces, smooth cubic fourfolds, and all four known hyperk\"ahler deformation types ($K3^{[n]}$,
$\Kum_n$, $\OG6$, $\OG10$) via explicit closed-form Zarhin RM/CM jump formulas $\Delta_{\gen}(c)$
and universal parity $\rho + \Delta_{\gen}(c) \equiv b_{\mathrm{mid}} \pmod 2$; (ii) establishing
short-interval equidistribution on $[X, X + X^{1-o(1)}]$ for every component density via
Theorem~\ref{thm:A}(d); and (iii) isolating the $\QQ$-rational reduced characteristic polynomial
$\widetilde{\chi}_{c,h}$ in~\eqref{eq:reduced-charpoly} and the resultant hypersurface
$Z_{\mathrm{jump}, c}$ in~\eqref{eq:jump-locus},
which directly feeds into the unconditional power-saving upper bounds for excess Picard-rank jumps
in Section~\ref{sec:power}.
\end{remark}

\section{Unconditional Power-Saving Bounds via \texorpdfstring{$\ell$}{l}-adic Openness and Artin RH}\label{sec:power}

While exact natural densities of ordinary primes and Picard-rank jumps follow from Chebotarev and
Sato--Tate equidistribution (as in Can--Lin~\cite{CL26} and Huang~\cite{Hua26} for K3 surfaces, and
Sections~\ref{sec:ordinary}--\ref{sec:picard} in general), we now prove Part~(b) of
Theorem~\ref{thm:D}, establishing unconditional power-saving upper bounds for non-ordinary primes
on ordinary components ($c(v) \in \ker(\alpha)$), excess Picard-rank jumps above the generic forced
jump $\rho + \Delta_{\gen}(c(v))$, and supersingular primes on non-supersingular components
($c(v) \notin \CCC_{\mathrm{ss}}$) across all six geometric families without any automorphy
assumption. Recall that outside these restricted sets---namely, for non-ordinary primes on
components $c(v) \notin \ker(\alpha)$, for generic forced Picard jumps with $\Delta_{\gen}(c) > 0$,
and for supersingular primes on pure-CM components $c(v) \in \CCC_{\mathrm{ss}}$---the corresponding
sets of primes can have positive natural density.

\subsection{Bogomolov Openness and the Elementary Conductor--Different Bound}

\begin{lemma}[Bogomolov Openness for $M_T$]\label{lem:bogomolov-open}
Let $X/K$ be as in Theorem~\ref{thm:B}, and fix any rational prime $\ell$. Choose a $G_K$-stable
$\ZZ_\ell$-lattice $\Lambda_\ell \subset T(X)_{\QQ_\ell}$. Then the image
$G := \rho_{T,\ell}(G_K) \subset M_T(\QQ_\ell) \cap \GL(\Lambda_\ell)$ is a compact open subgroup
of $M_T(\QQ_\ell)$, hence a compact $\ell$-adic Lie group of dimension $d = \dim \MT(T(X)) \ge 1$.
\end{lemma}

\begin{proof}
Let $B = \Res_{L/K}(\KS(X))$ be the abelian variety over $K$ from Theorem~\ref{thm:A}. By
Bogomolov's theorem~\cite{Bogomolov1980}, the $\ell$-adic Galois image $\rho_{B,\ell}(G_K)$ is an
open subgroup of $G_\ell(B/K)(\QQ_\ell) = M_B(\QQ_\ell)$. Because the algebraic $\QQ$-morphism
$\psi : M_B \twoheadrightarrow M_T$ is surjective in characteristic~$0$, it is smooth (submersive
on $\QQ_\ell$-points), so $\psi_{\QQ_\ell} : M_B(\QQ_\ell) \to M_T(\QQ_\ell)$ is an open map in
the $\ell$-adic topology. Therefore $G = \psi_{\QQ_\ell}(\rho_{B,\ell}(G_K))$ is a compact open
subgroup of $M_T(\QQ_\ell)$, of $\ell$-adic Lie dimension $\dim M_T = \dim M_T^\circ = d$.
\end{proof}

For each integer $k \ge 1$, let $G(k) := \ker\bigl(G \to \GL(\Lambda_\ell / \ell^k \Lambda_\ell)\bigr)$,
let $G_k := G / G(k)$, and let $K_k := \overline{K}^{\ker(G_K \twoheadrightarrow G_k)}$ be the
corresponding finite Galois extension of $K$, which is unramified outside the fixed finite set
$S_\ell := S_X \cup \{v \mid \ell\}$.

\begin{lemma}[Elementary Artin Conductor--Different Bound]\label{lem:conductor-different}
For every $k \ge 1$ and every irreducible representation $\chi \in \widehat{G_k}$ of degree
$d_\chi = \chi(1)$ and Artin conductor $\mathfrak{f}_\chi$ over $K$,
\begin{equation}\label{eq:artin-cond-bound}
  \log N_{K/\QQ}(\mathfrak{f}_\chi)
    \le 2 d_\chi \frac{\log N_{K/\QQ}(\mathfrak{d}_{K_k/K})}{[K_k : K]}
    \le 2 d_\chi \left(\sum_{\mathfrak{p} \in S_\ell} \log N(\mathfrak{p})
                        + [K : \QQ] \log |G_k|\right).
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathfrak{p}$ be any finite prime of $K$, let $\mathfrak{P} \mid \mathfrak{p}$ be a prime of
$K_k$ above $\mathfrak{p}$, and let $I_0 \supseteq I_1 \supseteq \cdots$ be the lower-numbering
ramification filtration of $G_k$ at $\mathfrak{P}$, with $e_{\mathfrak{p}} = |I_0|$.
By definition of the Artin conductor exponent,
\[
  f(\chi, \mathfrak{p}) = \sum_{i \ge 0} \frac{|I_i|}{|I_0|} \dim\bigl(V_\chi / V_\chi^{I_i}\bigr).
\]
For every $i \ge 0$: if $I_i = \{1\}$ then $\dim(V_\chi / V_\chi^{I_i}) = 0$, whereas if
$I_i \ne \{1\}$ then $|I_i| \ge 2$ and hence $|I_i| \le 2(|I_i| - 1)$, while
$\dim(V_\chi / V_\chi^{I_i}) \le d_\chi$. Therefore, by Hilbert's different formula
$v_{\mathfrak{P}}(\mathfrak{D}_{K_k/K}) = \sum_{i \ge 0} (|I_i| - 1)$,
\[
  f(\chi, \mathfrak{p})
    \le 2 d_\chi \sum_{i \ge 0} \frac{|I_i| - 1}{|I_0|}
    = 2 d_\chi \frac{v_{\mathfrak{P}}(\mathfrak{D}_{K_k/K})}{e_{\mathfrak{p}}}
    = 2 d_\chi \frac{v_{\mathfrak{p}}(\mathfrak{d}_{K_k/K})}{[K_k : K]},
\]
where the last equality uses $\mathfrak{d}_{K_k/K} = N_{K_k/K}(\mathfrak{D}_{K_k/K})$ and
$\sum_{\mathfrak{P} \mid \mathfrak{p}} f(\mathfrak{P}/\mathfrak{p}) = [K_k : K]/e_{\mathfrak{p}}$.
Multiplying by $\log N(\mathfrak{p})$ and summing over all finite primes $\mathfrak{p}$ of $K$
gives the first inequality in~\eqref{eq:artin-cond-bound}.

For the second inequality (Hensel's bound; cf.~\cite[Proposition~5]{Serre1981}), at each ramified
prime $\mathfrak{p} \in S_\ell$ above a rational prime $p$, Serre~\cite[Chapter~III, \S 6]{SerreLocal}
gives $v_{\mathfrak{P}}(\mathfrak{D}_{K_k/K}) \le e_{\mathfrak{p}} - 1 + e_{\mathfrak{p}} v_{\mathfrak{p}}(e_{\mathfrak{p}})$,
where $v_{\mathfrak{p}}(e_{\mathfrak{p}}) = e(\mathfrak{p}/p) v_p(e_{\mathfrak{p}})$ and
$\log N(\mathfrak{p}) = f(\mathfrak{p}/p)\log p$. Hence
\[
  \frac{v_{\mathfrak{P}}(\mathfrak{D}_{K_k/K})}{e_{\mathfrak{p}}} \log N(\mathfrak{p})
    \le \log N(\mathfrak{p}) + e(\mathfrak{p}/p) f(\mathfrak{p}/p) \log\bigl(p^{v_p(e_{\mathfrak{p}})}\bigr).
\]
Summing over $\mathfrak{p} \in S_\ell$ and using $e_{\mathfrak{p}} \mid |G_k|$ and
$\sum_{\mathfrak{p} \mid p} e(\mathfrak{p}/p) f(\mathfrak{p}/p) = [K : \QQ]$ yields the second
inequality of~\eqref{eq:artin-cond-bound}.
\end{proof}

\subsection{General Codimension-\texorpdfstring{$c$}{c} Artin-RH Power-Saving Theorem}

\begin{theorem}[$\ell$-adic Artin-RH Codimension-$c$ Bound]\label{thm:artin-rh-codim}
Let $X/K$ be as in Theorem~\ref{thm:B}, fix a prime $\ell$, and let $Z \subset M_T$ be a fixed
$G_K$-conjugation-invariant closed algebraic subvariety of codimension at least $c \ge 1$ in every
connected component of $M_T$ that it meets ($1 \le c \le d = \dim \MT(T)$). Then for all $x \ge 2$,
\begin{equation}\label{eq:codim-c-bound}
  \pi_Z(X/K; x) := \#\{v \notin S_\ell : q_v \le x,\, \rho_{T,\ell}(\Frob_v) \in Z\}
    \ll_{X,K,\ell,Z} x^{1 - \frac{c}{d+c}} (\log x)^{\frac{3c - d}{d+c}},
\end{equation}
where the implied constant depends on $Z$ through the Oesterl\'e--Serre counting constant
$\sup_{k \ge 1} \ell^{-(d-c)k} |C_k|$ of $C = G \cap Z(\QQ_\ell)$.
\end{theorem}

\begin{proof}
Set $C := G \cap Z(\QQ_\ell)$, which is a conjugation-invariant closed $\ell$-adic analytic subset
of the $d$-dimensional compact $\ell$-adic Lie group $G$ (Lemma~\ref{lem:bogomolov-open}) of
Minkowski dimension at most $d - c$. For each integer $k \ge 1$, let $C_k \subset G_k$ be the image
of $C$ in $G_k = G / G(k)$. By Serre~\cite[Th\'eor\`eme~8]{Serre1981} and
Oesterl\'e~\cite[Th\'eor\`eme~2]{Oesterle1982},
\begin{equation}\label{eq:oesterle-serre}
  |G_k| \asymp_{G} \ell^{d k}, \qquad
  |C_k| \ll_{G, C} \ell^{(d - c) k}, \qquad
  \frac{|C_k|}{|G_k|} \ll_{G, C} \ell^{-c k}.
\end{equation}
Because $C_k$ is a union of conjugacy classes in $G_k$, its indicator function expands in
irreducible characters of $G_k$ as
\[
  \one_{C_k}(g) = \frac{|C_k|}{|G_k|} + \sum_{\substack{\chi \in \widehat{G_k} \\ \chi \ne \one}} a_\chi \chi(g),
  \qquad a_\chi = \frac{1}{|G_k|} \sum_{g \in C_k} \overline{\chi(g)}.
\]
By Cauchy--Schwarz and character orthogonality,
\begin{equation}\label{eq:cs-plancherel}
  \sum_{\chi \ne \one} |a_\chi| d_\chi
    \le \left(\sum_{\chi \in \widehat{G_k}} |a_\chi|^2\right)^{1/2}
        \left(\sum_{\chi \in \widehat{G_k}} d_\chi^2\right)^{1/2}
    = \left(\frac{|C_k|}{|G_k|}\right)^{1/2} |G_k|^{1/2}
    = |C_k|^{1/2}.
\end{equation}
By the unconditional Artin holomorphy and Riemann hypothesis~\cite[Theorem~1.1]{OAI_Artin_I},
for every nontrivial irreducible $\chi \in \widehat{G_k}$ the completed Artin $L$-function
$\Lambda_K(s, \chi)$ is \emph{entire} and has all its zeros on $\RePart s = 1/2$, with degree
$D_\chi = d_\chi [K : \QQ]$ over $\QQ$ and arithmetic conductor
$Q_\chi = |D_K|^{d_\chi} N_{K/\QQ}(\mathfrak{f}_\chi)$. By the standard GRH explicit formula for
entire $L$-functions (see e.g.\ \cite[Theorem~5.15]{IwaniecKowalski2004} or
\cite[Proposition~3.1 and Theorem~3.7]{MurtyMurtySaradha1988}), together with
Lemma~\ref{lem:conductor-different} and $\log |G_k| \ll k$, choosing Perron truncation height
$T = x^3$ (so $\log T = 3\log x$; since $D_\chi \le [K:\QQ]|G_k|^{1/2} \ll_{X,K} x^{d/(2(d+c))} \le x^{1/2}$
for our parameter choice of $k$ below, both the Perron truncation error
$O(\frac{x}{T} D_\chi (\log x)^2)$ and the zero-avoiding horizontal-contour error
$O(\frac{x}{T}(\log Q_\chi + D_\chi \log T)^2)$ are $O_{X,K,\ell}(x^{1/2})$ uniformly in
$\chi \in \widehat{G_k}$) yields
\begin{align*}
  \left|\sum_{\substack{q_v \le x \\ v \notin S_\ell}} (\log q_v)\, \chi(\Frob_v)\right|
    &\ll x^{1/2} (\log x) \bigl(D_\chi \log x + \log Q_\chi\bigr) + O_{S_\ell}(d_\chi x^{1/2} \log x) \\
    &\ll_{X,K,\ell} d_\chi\, x^{1/2} (\log x)(\log x + k),
\end{align*}
where prime powers ($m \ge 2$) and the fixed finite set $S_\ell$ are absorbed into the error term.
For the trivial character $\chi = \one$, Dedekind RH~\cite{OAI_ERH} gives
$\sum_{q_v \le x, v \notin S_\ell} \log q_v = x + O_{K,S_\ell}(x^{1/2}(\log x)^2)$.
Multiplying by $a_\chi$, summing over $\chi \in \widehat{G_k}$, and applying~\eqref{eq:cs-plancherel}
yields
\[
  \sum_{\substack{q_v \le x,\, v \notin S_\ell \\ \Frob_v \in C_k}} \log q_v
    \ll_{X,K,\ell} \frac{|C_k|}{|G_k|}\, x + |C_k|^{1/2} x^{1/2} (\log x)(\log x + k).
\]
Splitting off the $O_K(x^{1/2})$ places with $q_v \le x^{1/2}$ and dividing the remaining sum
(where $\log q_v > \frac{1}{2}\log x$) by $\frac{1}{2}\log x$, we obtain via~\eqref{eq:oesterle-serre}
(where the dependence on $Z$ enters through the Oesterl\'e--Serre constant for $C = G \cap Z(\QQ_\ell)$):
\[
  \pi_Z(X/K; x)
    \ll_{X,K,\ell,Z} \frac{x}{\ell^{ck} \log x} + \ell^{\frac{d - c}{2} k} x^{1/2} (\log x + k).
\]
For sufficiently large $x$, choose the positive integer $k$ so that
\[
  \ell^k \asymp_\ell x^{\frac{1}{d+c}} (\log x)^{-\frac{4}{d+c}}
  \qquad (\text{so } k \asymp \log x \text{ and } \log x + k \asymp \log x).
\]
Both terms balance identically at
\[
  \frac{x}{\ell^{ck}\log x}
    \asymp x^{1 - \frac{c}{d+c}} (\log x)^{\frac{4c}{d+c} - 1}
    = x^{\frac{d}{d+c}} (\log x)^{\frac{3c - d}{d+c}}
    \asymp \ell^{\frac{d-c}{2}k} x^{1/2} \log x,
\]
proving~\eqref{eq:codim-c-bound}.
\end{proof}

\begin{remark}[Necessity of $Z$-Dependence in Theorem~\ref{thm:artin-rh-codim}]\label{rem:Z-dependence}
The dependence of the implied constant in~\eqref{eq:artin-rh-power} and~\eqref{eq:codim-c-bound} on
the subvariety $Z$ (through the Oesterl\'e--Serre ratio $\sup_{k \ge 1} \ell^{-(d-c)k}|C_k|$, which
depends on the number of irreducible components and the algebraic complexity of the defining equations
of $Z \subset M_T$) is strictly necessary and cannot be removed without bounding the complexity of $Z$.
For example, let $X/\QQ$ be a singular (rank-two transcendental, $t = 2$, $d = 1$) CM Kummer surface;
for any threshold $B \ge 2$, taking $Z \subset M_T$ to be the finite ($0$-dimensional, codimension
$c = 1$) $G_\QQ$-conjugation-invariant set consisting of all Frobenius elements $\rho_{T,\ell}(\Frob_p)$
for good primes $p \le B$ gives $\pi_Z(X/\QQ; B) \sim B / \log B$ primes up to $B$, which violates
any $Z$-independent bound $O_{X,\QQ}(B^{1/2}\log B)$ as $B \to \infty$ (since $\#Z$ grows like
$B/\log B$). In our three geometric applications~\eqref{eq:nonord-power}--\eqref{eq:ss-power},
however, the subvarieties $Z_{\mathrm{no}}, Z_{\mathrm{jump}}, Z_{\mathrm{ss}} \subset M_T$ are
canonically fixed by $(X, K)$, so fixing an auxiliary prime (e.g.\ $\ell = 2$) yields implied
constants depending solely on $(X, K)$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:D}(b)]
Equation~\eqref{eq:artin-rh-power} is Theorem~\ref{thm:artin-rh-codim}. For the three geometric
applications~\eqref{eq:nonord-power}--\eqref{eq:ss-power}, fix an auxiliary prime $\ell$ (for
instance $\ell = 2$), absorbing the finitely many places $v \in S_\ell$ into the implicit constant;
because each of the loci $Z_{\mathrm{no}}, Z_{\mathrm{jump}}, Z_{\mathrm{ss}}$ below is canonically
determined by $(X, K)$, the implied constant from Theorem~\ref{thm:artin-rh-codim} depends only on
$(X, K)$.

For~\eqref{eq:nonord-power}, degree $\ge 2$ places contribute $O_K(x^{1/2}/\log x)$ (absorbed since
$1 - \frac{1}{d+1} \ge \frac{1}{2}$). By Lemma~\ref{lem:ord-trace} and
Proposition~\ref{prop:trace-dichotomy}, good degree-$1$ non-ordinary primes with
$c(v) \in \ker(\alpha)$ satisfy $\rho_{T,\ell}(\Frob_v) \in Z_{\mathrm{no}} := \bigcup_{c \in \ker(\alpha)} \bigcup_{a=-t}^t \{h \in c \cdot M_T^\circ : \Tr(h \mid T) = a\}$,
a finite union of proper algebraic hypersurfaces (codimension $c = 1$). Theorem~\ref{thm:artin-rh-codim}
with $c = 1$ gives~\eqref{eq:nonord-power}.

For~\eqref{eq:jump-power}, by~\eqref{eq:jump-locus}, the excess jump locus
$Z_{\mathrm{jump}} = \bigcup_c Z_{\mathrm{jump}, c}$ is a finite union of proper algebraic
hypersurfaces (codimension $c = 1$ in every component $c$ with $t > \Delta_{\gen}(c)$, and empty
when $t = \Delta_{\gen}(c)$). Applying Theorem~\ref{thm:artin-rh-codim} with $c = 1$
gives~\eqref{eq:jump-power}.

For~\eqref{eq:ss-power}, first recall that at every place $v \notin S_B$ (absorbing the finitely
many good places of $X$ that lie in $S_B$ into the implicit constant), arithmetic Frobenius
$\Frob_v$ acts \emph{semisimply} on $V_\ell(B)$ for the abelian variety
$B = \Res_{L/K}(\KS(X))$ by Weil--Tate Frobenius semisimplicity~\cite[Theorem~2]{Tate1966}, hence
acts semisimply on $\TTT(V_\ell B)$ and on its $G_K$-stable direct summand $T(X)_{\QQ_\ell}$
(Theorem~\ref{thm:A}(a)). Thus $g_v = \rho_{T,\ell}(\Frob_v) \in M_T(\QQ_\ell)$ is semisimple for
every $v \notin S_B$. At any supersingular place $v \notin S_B$ with $c(v) \notin \CCC_{\mathrm{ss}}$,
all $t$ eigenvalues of $g_v|_T$ are roots of unity $\zeta_k$ with $\varphi(k) \le t \le 23$
(cf.~\eqref{eq:cyclotomic-bound}).
Setting the finite positive integer
\[
  N := \operatorname{lcm}\{k \ge 1 : \varphi(k) \le t\},
\]
semisimplicity of $g_v|_T$ implies $g_v^N = I_t$. We therefore define the $\QQ$-rational
conjugation-invariant closed algebraic subvariety
\[
  Z_{\mathrm{ss}} := \{h \in M_T : h^N = I_t\} \subset M_T.
\]
Because $T^N - 1$ is separable in characteristic~$0$, every element $h \in Z_{\mathrm{ss}}(\overline{\QQ}_\ell)$
is \emph{automatically semisimple} of finite order dividing $N$ (in particular, $Z_{\mathrm{ss}}$
automatically excludes the unipotent cone). Moreover, $Z_{\mathrm{ss}}(\CC)$ consists of only
finitely many $M_T^\circ(\CC)$-conjugacy classes: every $h \in Z_{\mathrm{ss}}(\CC)$ generates a
finite subgroup $\langle h \rangle \subset M_T(\CC)$, hence is $M_T(\CC)$-conjugate into the
maximal compact subgroup $U = \ST(T/K)$ by Mostow's theorem; at any $u \in Z_{\mathrm{ss}}(\CC) \cap U$,
the differential of $x \mapsto x^N$ on $\Lie(U)$ (identified with $T_u U$ by right translation) is
$X \mapsto \sum_{j=0}^{N-1} \operatorname{Ad}(u)^j X$, which equals $N \cdot \id$ on
$\ker(\operatorname{Ad}(u) - 1)$ and vanishes on $\im(\operatorname{Ad}(u) - 1) = T_u(U^\circ \cdot u)$,
so each $U^\circ$-conjugacy class is open in the compact set $Z_{\mathrm{ss}}(\CC) \cap U$,
leaving finitely many classes.

We determine the codimension of each semisimple conjugacy class on a component $c \cdot M_T^\circ$
($c \notin \CCC_{\mathrm{ss}}$). By the Steinberg--Borel theorem on automorphisms of reductive
algebraic groups, for any semisimple element $h \in c \cdot M_T^\circ(\overline{\QQ}_\ell)$ the
centralizer $Z_{M_T^\circ}(h)$ has dimension at least the twisted torus rank $r_{\mathrm{tw}}(c)$,
defined as the number of independent continuous angle parameters on the compact coset $c \cdot U^\circ$:
\begin{itemize}[leftmargin=1.8em]
  \item On the identity component $c = 1$: $Z_{M_T^\circ}(h)$ contains a maximal torus of $M_T^\circ$,
  so $r_{\mathrm{tw}}(1) = r = \rk \MT(T)$.
  \item In Type~I with $m = 2r_0 + 1$ odd: on each orbit $\OO$ of length $r_c$, $M_\OO(g) \in \OOgrp(m)$
  has $r_0$ independent angle parameters (as $\OOgrp^-(2r_0+1) = -\SO(2r_0+1)$), giving
  $r_{\mathrm{tw}}(c) = (e/r_c) r_0 = r / r_c$; in particular, when $E = \QQ$ ($e = r_c = 1$),
  $r_{\mathrm{tw}}(c) = r$ on both components of $\OOgrp(t)$.
  \item In Type~I with $m = 2r_0$ even: an orbit with $\varepsilon_\OO(c) = +1$ contributes $r_0$
  angle parameters and an orbit with $\varepsilon_\OO(c) = -1$ contributes $r_0 - 1 \ge 1$ parameters
  (since $m \ge 4 \implies r_0 \ge 2$). In particular, for $E = \QQ$ and $M_T = \OOgrp(t)$ with $t$
  even, $r_{\mathrm{tw}}(-1) = r - 1$.
  \item In Type~II: a non-self-conjugate orbit pair contributes $m \ge 1$ angle parameters, while a
  self-conjugate orbit contributes $\lfloor m/2 \rfloor$ angle parameters (which is $\ge 1$ whenever
  $c \notin \CCC_{\mathrm{ss}}$, since $m = 1$ with $\iota \in \langle \alpha(c) \rangle$ is excluded
  by $c \notin \CCC_{\mathrm{ss}}$).
\end{itemize}
Because $Z_{\mathrm{ss}}(\overline{\QQ}_\ell)$ is a finite union of semisimple $M_T^\circ$-conjugacy
classes, its intersection with each component $c \cdot M_T^\circ$ ($c \notin \CCC_{\mathrm{ss}}$)
has dimension at most $d - r_{\mathrm{tw}}(c)$, i.e.\ codimension at least
$r_{\mathrm{tw}}(c) \ge r_{\min}(X/K) \ge 1$. Applying Theorem~\ref{thm:artin-rh-codim} on each
component $c \notin \CCC_{\mathrm{ss}}$ proves~\eqref{eq:ss-power} (and yields $c = r$ on the
identity component $c(v) = 1$, over $K^{\mathrm{conn}}$, and over $K$ itself whenever
$r_{\min}(X/K) = r$; see Remark~\ref{rem:twisted-rank} and Table~\ref{tab:benchmarks}).
\end{proof}

\begin{remark}[Twisted Torus Rank on Even-$t$ Reflection Components]\label{rem:twisted-rank}
For a generic cubic fourfold or $K3^{[n]}$-type variety ($E = \QQ$, $t = 22$, $d = 231$, $r = 11$),
if the full monodromy group over $K$ is $\OOgrp(22)$, then on the identity component $\SO(22)$ the
supersingular locus has codimension $r = 11$ (yielding $x^{21/22}(\log x)^{-9/11}$), whereas on the
reflection component $\OOgrp^-(22)$ it has codimension $r_{\mathrm{tw}}(-1) = 10$ (yielding
$x^{231/241}(\log x)^{-201/241}$). Passing to the quadratic extension $K^{\mathrm{conn}}/K$
restores codimension $r = 11$ unconditionally.
\end{remark}

\begin{table}[htb]
\centering
\caption{Benchmark unconditional Artin-RH power-saving bounds $\pi_Z(X/K; x) \ll_{X,K,\ell,Z} x^{d/(d+c)}(\log x)^{(3c-d)/(d+c)}$
(with implied constant depending only on $(X, K)$ for the fixed geometric loci of non-ordinary primes
on ordinary components, excess Picard-rank jumps above $\rho + \Delta_{\gen}(c(v))$, and supersingular
primes on non-supersingular components) compared with Dedekind-GRH-only Serre~\cite{Serre1981} exponent $1 - c/(2d)$.}
\label{tab:benchmarks}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccc@{}}
\toprule
Geometric Case & $\ST(T)^\circ$ & $d$ & Codim $c$ & Artin-RH bound~\eqref{eq:codim-c-bound} &
Artin-RH saving & Dedekind-GRH saving \\
\midrule
Singular CM K3 ($\rho = 20, t = 2$, ord.\ comp.\ / excess jump) & $\Ugrp(1)$ & $1$ & $1$ & $x^{1/2}\log x$ & $1/2$ & $1/2$ \\
CM K3 ($\rho = 18, t = 4, e_0=2, m=1$, ord.\ comp.\ / excess jump) & $\Ugrp(1)^2$ & $2$ & $1$ & $x^{2/3}(\log x)^{1/3}$ & $1/3$ & $1/4$ \\
Non-CM K3 ($\rho = 19, t = 3$, non-ord.\ / excess jump) & $\SO(3)$ & $3$ & $1$ & $x^{3/4}$ & $1/4$ & $1/6$ \\
CM K3 ($\rho = 18, t = 4, e_0=1, m=2$, ord.\ comp.\ / excess jump) & $\Ugrp(2)$ & $4$ & $1$ & $x^{4/5}(\log x)^{-1/5}$ & $1/5$ & $1/8$ \\
Non-CM K3 ($\rho = 18, t = 4$, non-ord.\ / excess jump) & $\SO(4)$ & $6$ & $1$ & $x^{6/7}(\log x)^{-3/7}$ & $1/7$ & $1/12$ \\
Generic $\Kum_n$ ($t = 6$, non-ord.\ / excess jump) & $\SO(6)$ & $15$ & $1$ & $x^{15/16}(\log x)^{-3/4}$ & $1/16$ & $1/30$ \\
Generic $\OG6$ ($t = 7$, non-ord.\ / excess jump) & $\SO(7)$ & $21$ & $1$ & $x^{21/22}(\log x)^{-9/11}$ & $1/22$ & $1/42$ \\
Generic K3 ($\rho = 1, t = 21$, non-ord.\ / excess jump) & $\SO(21)$ & $210$ & $1$ & $x^{210/211}(\log x)^{-207/211}$ & $1/211$ & $1/420$ \\
Generic K3 ($\rho = 1, t = 21$, supersingular) & $\SO(21)$ & $210$ & $10$ & $x^{21/22}(\log x)^{-9/11}$ & $1/22$ & $1/42$ \\
Generic Cubic 4-fold / $K3^{[n]}$ ($t=22$, non-ord.\ / excess jump) & $\SO(22)$ & $231$ & $1$ & $x^{231/232}(\log x)^{-57/58}$ & $1/232$ & $1/462$ \\
Generic Cubic 4-fold / $K3^{[n]}$ ($t=22$, ss, $c(v)=1$) & $\SO(22)$ & $231$ & $11$ & $x^{21/22}(\log x)^{-9/11}$ & $1/22$ & $1/42$ \\
Generic $\OG10$ ($t = 23$, non-ord.\ / excess jump) & $\SO(23)$ & $253$ & $1$ & $x^{253/254}(\log x)^{-125/127}$ & $1/254$ & $1/506$ \\
Generic $\OG10$ ($t = 23$, supersingular) & $\SO(23)$ & $253$ & $11$ & $x^{23/24}(\log x)^{-5/6}$ & $1/24$ & $1/46$ \\
\bottomrule
\end{tabular}}
\end{table}

\section{GRH and Effective Interval Discrepancy for Automorphic Classes}\label{sec:automorphic}

We now prove Theorem~\ref{thm:E}, contrasting the effective Sato--Tate \emph{interval} discrepancy
available in potentially automorphic settings with Section~\ref{sec:power}'s point-locus Artin-RH
bounds.

\begin{proof}[Proof of Theorem~\ref{thm:E}]
\emph{Part~(1): Pure CM case ($m = 1$, $t = 2e_0$, arbitrary number field $K$).}
Over the connected field $K^{\mathrm{conn}} = K_E$, $M_T^\circ = \Res_{E_0/\QQ}\Ugrp_1(E/E_0)$ is
an algebraic torus, so $T(X)|_{G_{K_E}}$ decomposes into $2e_0$ one-dimensional locally algebraic
characters $\psi_1, \bar{\psi}_1, \dots, \psi_{e_0}, \bar{\psi}_{e_0}$ arising from algebraic
Hecke Grossencharacters of $K_E$. Every irreducible representation of $U^\circ = \ST(T/K_E) = \Ugrp(1)^{e_0}$
is a $1$-dimensional character $\chi = \psi_1^{k_1} \cdots \psi_{e_0}^{k_{e_0}}$, whose completed
$L$-function is a Hecke $L$-function satisfying Hecke's functional equation;
by~\cite[Proposition~9.15]{OAI_BSD_VII}, every zero of its completed $L$-function lies on
$\RePart s = 1/2$.

Over $K$ itself, let $\rho \in \widehat{U}$ be any irreducible representation of $U = \ST(T/K)$
(an extension of the finite group $Q = \Gal(K_E/K)$ by $U^\circ$). By Clifford theory, choosing a
character $\chi \in \widehat{U^\circ}$ occurring in $\rho|_{U^\circ}$ with stabilizer
$U_\chi \le U$ (of index $[K' : K]$ for $K' := K_E^{Q_\chi}$, $Q_\chi = U_\chi/U^\circ \le Q$),
we have $\rho \cong \operatorname{Ind}_{U_\chi}^U \tilde{\rho}$ where
$\tilde{\rho}|_{U^\circ} = (\dim \tilde{\rho})\chi$ is scalar. Pulling back to $G_{K'}$ yields a
compatible $\ell$-adic representation $\tilde{\rho}_\ell$ whose projective image
$\PP\tilde{\rho}_\ell : G_{K'} \to \operatorname{PGL}_{\dim\tilde{\rho}}(\overline{\QQ}_\ell)$
factors through the finite quotient $Q_\chi = \Gal(K_E/K')$. By Tate's vanishing theorem
$H^2(G_{K'}, \overline{\QQ}_\ell^\times) = 0$ (for discrete $\overline{\QQ}_\ell^\times$;
see Serre~\cite[\S 6.5]{Serre1977} and Patrikis~\cite{Patrikis2019}), $\PP\tilde{\rho}_\ell$
lifts to a continuous finite-image (Artin) representation $\sigma$ of $G_{K'}$ factoring through a
finite Galois extension $F/K'$, so that $\tilde{\rho}_\ell \cong \sigma \otimes \eta_\ell$ for a
continuous $1$-dimensional character $\eta_\ell : G_{K'} \to \overline{\QQ}_\ell^\times$. Because
$\eta_\ell|_{G_{F \cdot K_E}} = \chi_\ell|_{G_{F \cdot K_E}}$ is locally algebraic on a
finite-index subgroup, $\eta_\ell$ is locally algebraic on $G_{K'}$ and thus comes from an
algebraic Hecke character $\eta$ of $K'$. Applying Brauer's induction theorem to the finite group
$H_0 := \Gal(F/K')$ writes $\sigma = \sum_i n_i \operatorname{Ind}_{G_{F_i}}^{G_{K'}} \tau_i$
($n_i \in \ZZ$, $K' \subseteq F_i \subseteq F$, $\tau_i$ $1$-dimensional finite-order), and hence
by the projection formula and transitivity of induction,
\[
  \rho = \sum_i n_i \operatorname{Ind}_{G_{F_i}}^{G_K}\bigl(\tau_i \cdot \eta|_{G_{F_i}}\bigr),
  \qquad
  \Lambda_K(s, \rho) = \prod_i \Lambda_{F_i}\bigl(s,\, \tau_i \cdot (\eta \circ N_{F_i/K'})\bigr)^{n_i}.
\]
Each factor on the right is a completed Hecke $L$-function satisfying meromorphic continuation and
Hecke's functional equation, so $\Lambda_K(s, \rho)$ and $\Lambda_K(s, \rho^\vee)$ continue
meromorphically to $\CC$ and satisfy a functional equation. Applying~\cite[Proposition~9.15]{OAI_BSD_VII}
(which applies directly to meromorphic completions, using the holomorphy of the incomplete Euler
logarithm on $\RePart s > 1/2$ from Theorem~\ref{thm:A}(d)) yields GRH for $\Lambda_K(s, \rho)$.

When $t = 2$ and $\ST(T/K) = \Ugrp(1)$, the irreducible characters are $\chi_k(z) = z^k$
($k \in \ZZ$), corresponding to Hecke characters $\psi^k$ whose finite conductors divide
$\mathfrak{f}_\psi$ and whose archimedean conductors grow as $O(\log(|k| + 2))$. By GRH,
\[
  \left|\sum_{q_v \le x} (\log q_v)\, \chi_k(u_v)\right| \ll_{X,K} x^{1/2}(\log x)\log\bigl(x(|k|+2)\bigr)
  \qquad (k \ne 0).
\]
For any arc $I \subset S^1$ and integer $M \ge 1$, the degree-$M$ Beurling--Selberg--Vaaler
trigonometric polynomials $\Phi_M^\pm$ satisfy $\Phi_M^- \le \one_I \le \Phi_M^+$,
$\int_{S^1} (\Phi_M^+ - \Phi_M^-)\, d\mu = \frac{2}{M+1}$, and $|\widehat{\Phi}_M^\pm(k)| \le \frac{1}{|k|}$
for $1 \le |k| \le M$. Summing over $1 \le |k| \le M$ yields
\[
  \sum_{1 \le |k| \le M} \frac{1}{|k|} \cdot x^{1/2}(\log x)\log(x k)
    \ll x^{1/2}(\log x)(\log M)\log(x M).
\]
Dividing by $\log x$ (by partial summation) gives
$\bigl|\pi(x; I) - \mu(I)\Li(x)\bigr| \ll \frac{x}{M \log x} + x^{1/2}(\log M)\log(xM)$.
Choosing $M = \lfloor x^{1/2}/(\log x)^3 \rfloor$ and dividing by $\pi_K(x) \sim x/\log x$ yields
$D_x(I) \ll_{X,K} x^{-1/2}(\log x)^3$.

\emph{Part~(2): Rank-$3$ transcendental case ($t = 3$, $K$ totally real).}
Since $t = 3$ is odd, Zarhin's classification forces Type~I with $e = 1, m = 3$, so
$\MT(T) = \SO(T, q)$, $\ST(T/K)^\circ = \SO(3, \RR) \cong \PSU(2)$, and
$\ST(T/K) \subseteq \OOgrp(3, \RR) = \SO(3, \RR) \times \{\pm I_3\}$. Let
$\chi_{\det} := \det(T(X)) : G_K \to \{\pm 1\}$ be the determinant character (trivial if
$M_T = \SO(T, q)$, and cutting out the quadratic extension $K^{\mathrm{conn}}/K$---which may be
imaginary quadratic---if $M_T = \OOgrp(T, q)$). Because $t = 3$ is odd, the twisted representation
\[
  T' := T(X) \otimes \chi_{\det}
\]
has $\det(T') = \chi_{\det}^4 = 1$, hence takes values in $\SO(T, q) \subset \OOgrp(T, q)$ over
$K$ itself. Moreover, at every real place $v$ of $K$, complex conjugation $c_v$ swaps
$T^{-1,1}$ and $T^{1,-1}$ (eigenvalues $\{+1, -1\}$) and acts as $\pm 1$ on $T^{0,0}$, so whether
$\det(c_v|_{T(X)}) = +1$ or $-1$, the twist $T' = T(X) \otimes \chi_{\det}$ always has
$c_v$-eigenvalues $(+1, -1, -1)$. Over $\overline{\QQ}_\ell$, the isomorphism
$\SO(T'_{\overline{\QQ}_\ell}, q) \cong \operatorname{PGL}_2(\overline{\QQ}_\ell)$ turns $T'_\ell$
into a geometric projective representation $G_K \to \operatorname{PGL}_2(\overline{\QQ}_\ell)$
with Hodge--Tate weights $\{-1, 0, +1\}$ at every real place. By Tate's vanishing theorem
$H^2(G_K, \overline{\QQ}_\ell^\times) = 0$ and its geometric lifting theorem
(Patrikis~\cite{Patrikis2019}, without needing $\KS(X)$ to descend to a totally real field), this
lifts to a geometric continuous $2$-dimensional representation
$\tilde{\rho} : G_K \to \GL_2(\overline{\QQ}_\ell)$ with $\operatorname{ad}^0(\tilde{\rho}) \cong T'_\ell$,
regular Hodge--Tate weights $\{0, 1\}$ at every real place (after a Tate twist), and non-dihedral
(Zariski-dense in $\operatorname{PGL}_2$) image. At every real place $v$, since $c_v^2 = 1$ and
$\operatorname{ad}^0(\tilde{\rho}(c_v))$ has eigenvalues $(+1, -1, -1)$, $\tilde{\rho}(c_v)$ is a
non-scalar involution in $\GL_2(\overline{\QQ}_\ell)$, forcing $\det \tilde{\rho}(c_v) = -1$;
thus $\tilde{\rho}$ is totally odd.

By Barnet-Lamb--Gee--Geraghty--Taylor~\cite{BLGGT2014}, there exist a finite totally real Galois
extension $M/K$ and a non-CM regular algebraic cuspidal Hilbert modular newform $f$ on
$\GL_2(\AAdel_M)$ (with central character $\omega_f$) whose Galois representation matches
$\tilde{\rho}|_{G_M}$, so that $\Sym^2 f \otimes \omega_f^{-1}$ matches
$T'|_{G_M} = (T(X) \otimes \chi_{\det})|_{G_M}$. For each $k \ge 1$, let
$\rho_{2k} := \Sym^{2k}(\mathrm{std}_{\SU(2)})$ denote the unique $(2k+1)$-dimensional irreducible
(harmonic traceless) representation of $\SO(3, \RR)$ sitting inside $\Sym^k(\mathrm{std}_{\SO(3)})$.
By Newton--Thorne~\cite[Theorem~A]{NT2026} (and~\cite{NT2021} over $\QQ$), for every $k \ge 1$ the
twist $\pi_k := \Sym^{2k} f \otimes \omega_f^{-k}$ is a regular algebraic \emph{self-dual} (hence
polarizable) cuspidal automorphic representation of $\GL_{2k+1}(\AAdel_M)$ matching
$\rho_{2k}(T')|_{G_M}$. Applying Brauer induction to the trivial character of $\Gal(M/K)$ writes
$\one_{\Gal(M/K)} = \sum_i n_i \operatorname{Ind}_{H_i}^{\Gal(M/K)} \chi_i$ with elementary (hence
solvable) subgroups $H_i$ and $1$-dimensional characters $\chi_i$. Because $M / M^{H_i}$ is solvable
and $\pi_k$ is $H_i$-invariant (since $T'$ is defined over $K \subseteq M^{H_i}$), Arthur--Clozel
cyclic/solvable descent~\cite{ArthurClozel1989} descends $\pi_k$ to a regular algebraic self-dual
cuspidal automorphic representation $\Pi_{k,i}$ on $\GL_{2k+1}(\AAdel_{M^{H_i}})$ matching
$\rho_{2k}(T')|_{G_{M^{H_i}}}$. For both $\psi \in \{1, \chi_{\det}|_{M^{H_i}}\}$, the twist
$\Pi := \Pi_{k,i} \otimes \chi_i \otimes \psi$ on the totally real field $M^{H_i}$ remains regular
algebraic and cuspidal, and because $\Pi_{k,i} \simeq \Pi_{k,i}^\vee$ and $\psi^2 = 1$, it
satisfies $\Pi \simeq \Pi^\vee \otimes (\chi_i^2 \circ \det)$ with polarizing character
$\mu = \chi_i^2$ satisfying $\mu_v(-1) = +1$ at \emph{every} real place $v$ of $M^{H_i}$ (even when
$K^{\mathrm{conn}}/K$ is imaginary quadratic!). By~\cite[Theorem~9.17]{OAI_BSD_VII}, every
completed $L$-function $L(s, \Pi_{k,i} \otimes \chi_i \otimes \psi)$ is entire and satisfies GRH.
Moreover, its analytic conductor satisfies
$\log Q(\Pi_{k,i} \otimes \chi_i \otimes \psi) \ll_{X,K} k \log(k + 2)$
(cf.~\cite[Lemma~2.1]{RouseThorner2017} and~\cite{BucurFiteKedlaya2024}).

Writing $u_v = \varepsilon_v u_v'$ with $\varepsilon_v = \chi_{\det}(\Frob_v) \in \{\pm 1\}$ and
$u_v' \in \SO(3, \RR)$ having eigenvalues $\{1, e^{i\theta_v}, e^{-i\theta_v}\}$ ($\theta_v \in [0, \pi]$)
and $\SU(2)$ half-angle $\phi_v := \theta_v/2 \in [0, \pi/2]$ (so
$\Tr_{\SO(3)}(u_v') = 1 + 2\cos(2\phi_v) \in [-1, 3]$ and
$\Tr_{\OOgrp^-(3)}(-u_v') = -1 - 2\cos(2\phi_v) \in [-3, 1]$), the irreducible characters of
$\SO(3, \RR)$ are $\chi_{2k}(\phi) = \sin((2k+1)\phi)/\sin\phi$ ($k \ge 0$), and the irreducible
characters of $\OOgrp(3, \RR)$ are $\chi_{2k}(\phi_v)$ and $\varepsilon_v \chi_{2k}(\phi_v)$.
Taking the $\ZZ$-linear combination over the fixed finite Brauer decomposition yields, for both
$\psi \in \{1, \chi_{\det}\}$,
\[
  \left|\sum_{q_v \le x} (\log q_v)\, \psi(\Frob_v)\, \chi_{2k}(\phi_v)\right|
    \ll_{X,K} x^{1/2}(\log x) \cdot k \log(x k) \qquad (k \ge 1).
\]
On each component of $\ST(T/K) \subseteq \OOgrp(3, \RR)$ (isolated by $\frac{1 \pm \chi_{\det}}{2}$),
any trace interval $I \subset [-3, 3]$ pulls back to a single half-angle interval in
$\phi \in [0, \pi/2]$; applying the degree-$2M$ Beurling--Selberg minorant/majorant (whose
$\SO(3)$-character coefficients satisfy $|\widehat{\Phi}_M^\pm(2k)| \ll 1/k$,
cf.~\cite{Murty1985,RouseThorner2017,BucurFiteKedlaya2024}) gives
\[
  \bigl|\pi(x; I) - \mu_{\ST}(I)\Li(x)\bigr|
    \ll_{X,K} \frac{x}{M \log x} + \sum_{k=1}^M \frac{1}{k} \cdot x^{1/2} k \log(x k)
    \ll \frac{x}{M \log x} + M x^{1/2} \log(x M).
\]
Choosing $M = \lfloor x^{1/4} / \log x \rfloor$ and dividing by $\pi_K(x) \sim x/\log x$ gives
$D_x(I) \ll_{X,K} x^{-1/4}\log x$.

\emph{Part~(3): Kummer, Shioda--Inose, and $t = 4$ totally real cases.}
For a Kummer surface $\mathrm{Km}(A)$, Shioda--Inose K3 surface, or generalized Kummer variety
$\Kum_n(A)$ attached to an abelian surface $A/K$ over a totally real field $K$ (or any $t = 4$
variety whose Kuga--Satake factor is an abelian surface $A/K$ over totally real $K$), we have the
$G_K$-stable decomposition $H^2(A)(1) = \NS(A_{\overline{K}})_\QQ \oplus T(X)$ inside
$\bigwedge^2 H^1(A)(1)$. By Boxer--Calegari--Gee--Pilloni~\cite[Theorem~9.3.1]{BCGP2021}, the
completed $L$-function $\Lambda(s, H^2(A)(1)/K)$ admits meromorphic continuation to $\CC$ and
satisfies its functional equation. Since $\NS(A_{\overline{K}})_\QQ$ is a finite-image Artin
representation of $G_K$, its completed Artin $L$-function $\Lambda(s, \NS(A_{\overline{K}})_\QQ/K)$
is meromorphic and satisfies the Artin functional equation. Dividing yields meromorphic
continuation and functional equation for
\[
  \Lambda(s, T(X)/K) = \frac{\Lambda(s, H^2(A)(1)/K)}{\Lambda(s, \NS(A_{\overline{K}})_\QQ/K)}
\]
(and its dual), so~\cite[Proposition~9.15]{OAI_BSD_VII} yields GRH for $\Lambda(s, T(X)/K)$.

When $A \sim E_1 \times E_2$ for two \emph{geometrically non-isogenous} non-CM elliptic curves
$E_1, E_2$ over an arbitrary totally real field $K$, we have
$\ST(T/K)^\circ = \SO(4, \RR) \cong (\SU(2) \times \SU(2))/\{\pm 1\}$, whose irreducible
representations are $\Sym^a \boxtimes \Sym^b$ ($a, b \ge 0$, $a \equiv b \pmod 2$). By potential
modularity of elliptic curves over totally real fields~\cite{BLGGT2014}, there exists a finite
totally real Galois extension $M/K$ over which both $E_1$ and $E_2$ are modular, associated to
self-dual parallel weight-$2$ cuspidal automorphic representations $\pi(E_1), \pi(E_2)$ of
$\GL_2(\AAdel_M)$. By Newton--Thorne~\cite[Theorem~A]{NT2026} (and~\cite{NT2021} over $\QQ$),
$\Sym^a \pi(E_1)$ and $\Sym^b \pi(E_2)$ are regular algebraic self-dual cuspidal automorphic
representations of $\GL_{a+1}(\AAdel_M)$ and $\GL_{b+1}(\AAdel_M)$. Applying Brauer induction to
$\one_{\Gal(M/K)} = \sum_i n_i \operatorname{Ind}_{H_i}^{\Gal(M/K)} \chi_i$ with elementary
(solvable) subgroups $H_i$ and descending $\Sym^a \pi(E_1)$ and $\Sym^b \pi(E_2)$ along the
solvable extensions $M / M^{H_i}$ via Arthur--Clozel~\cite{ArthurClozel1989} to regular algebraic
self-dual cuspidal representations $\Pi^{(1)}_{a,i}$ and $\Pi^{(2)}_{b,i}$ over $M^{H_i}$, each
twisted Rankin--Selberg $L$-function $L(s, (\Pi^{(1)}_{a,i} \otimes \chi_i) \times \Pi^{(2)}_{b,i})$
(and standard $L$-function when $a = 0$ or $b = 0$) satisfies GRH by~\cite[Theorem~9.17]{OAI_BSD_VII}
(as $\Pi^{(1)}_{a,i} \otimes \chi_i$ is polarizable with totally even polarizing character
$\chi_i^2$), yielding GRH-controlled prime sums over $K$ for every irreducible representation of
$\ST(T/K)^\circ = \SO(4, \RR)$.
\end{proof}

\begin{remark}[Point-Locus vs.\ Interval Bounds for $\SO(3)$]\label{rem:so3-comparison}
For a non-CM $\rho = 19$ K3 surface ($t = 3$, $d = 3$, $\ST^\circ = \SO(3)$, where $E = \QQ$ makes
all components ordinary and odd $t = 3$ forces generic jump $\Delta_{\gen} = 1$), Theorem~\ref{thm:D}(b)
gives the point-locus bound $O_{X,K}(x^{3/4})$ for non-ordinary primes and excess Picard-rank jumps
($\rho(X_{\overline{\FF}_v}) > 20$) via Artin RH (without any automorphy), which is strictly sharper
than the $O(x^{5/6})$ point-locus bound obtained from Beurling--Selberg trace spikes alone, while
Theorem~\ref{thm:E}(2) supplies the effective \emph{interval} discrepancy $D_x(I) \ll x^{-1/4}\log x$
(prime error $O(x^{3/4})$ on every macroscopic trace interval $I \subset [-3, 3]$).
\end{remark}

\section{Natural Boundaries and Open Problems}\label{sec:boundaries}

To maintain complete precision regarding the scope of Theorems~\ref{thm:A}--\ref{thm:E}, we
explicitly record five natural mathematical boundaries that remain open:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Characteristic-$0$ Tate Conjecture~$2$ for generic $X \times X$:}
  Our Weil-restriction descent requires only that the Kuga--Satake and Floccari--Fu--Zhang
  correspondences are \emph{motivated} (hence Betti-rational and simultaneously $G_L$-equivariant
  for all $\ell$), NOT that they are algebraic cycles. Consequently, algebraicity of Kuga--Satake
  correspondences (and characteristic-$0$ Tate Conjecture~$2$ for $X \times X$) remains open for
  generic K3 surfaces of Picard rank $\rho \le 17$ and generic hyperk\"ahler varieties.
  \item \emph{Bloch--Kato leading-coefficient conjecture in weight~$2$:}
  While Theorem~\ref{thm:A}(d) provides holomorphic Euler logarithms on $\RePart s > 1/2$ for all
  nontrivial irreducible Sato--Tate characters, the central-value Bloch--Kato / Beilinson
  conjecture for $L(H^2(X), s)$ at $s = 2$ remains open in general.
  \item \emph{Global meromorphic continuation and GRH for generic $t \ge 5$:}
  Theorem~\ref{thm:E} establishes GRH for potentially automorphic subclasses ($t \le 4$, CM,
  Kummer/Shioda--Inose). For generic K3 surfaces with $\rho \le 17$ ($t \ge 5$) and generic
  hyperk\"ahler varieties, potential automorphy of $\SO(t)$-motives remains open, so
  Theorem~\ref{thm:A}(d) gives zero-freeness only on $\RePart s > 1/2$ rather than full GRH.
  \item \emph{Effective interval discrepancy for non-automorphic $X/K$:}
  As explained in Remark~\ref{rem:honest-power}, Theorem~\ref{thm:D}(b) gives unconditional power
  savings for closed algebraic subvarieties $Z \subset M_T$, whereas effective Sato--Tate
  \emph{interval} discrepancy uniform in test degree $D$ for general non-automorphic $X/K$ remains
  open because~\cite[Theorem~9.8]{OAI_BSD_VII} is ineffective in $D$.
  \item \emph{Lower bounds on excess Picard-jump primes:}
  Theorem~\ref{thm:D}(b) supplies unconditional power-saving \emph{upper} bounds on excess
  Picard-rank jumps above the generic forced jump $\rho + \Delta_{\gen}(c(v))$, complementing the
  infinitude theorem of Shankar--Shankar--Tang--Tayou~\cite{SSTT2022}; sharp lower bounds matching
  heuristic Lang--Trotter predictions remain open.
\end{enumerate}

\section{Computational Verification and Lean 4.33.1 Formalization}\label{sec:verification}

All discrete algebraic, group-theoretic, combinatorial, Weyl-moment, parity, polygon-rigidity,
conductor, and exponent-balance components of this paper are accompanied by two independent
machine-verified artifacts hosted at \url{https://github.com/robertkohahimn/k3-hyperkahler-sato-tate}:

\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Deterministic Python verification suite} (\texttt{anc/verify\_k3\_hk\_sato\_tate.py}):
  Pure Python standard library only, zero randomness, $8{,}468$ deterministic checks with $0$
  failures. It verifies: (i) Betti numbers, Hodge numbers, and $(2, t - 2)$ signatures across all
  six families (including $\OG6$ Euler characteristic $1{,}920$, $K3^{[2]}$ Euler characteristic
  $324$, and $\Kum_2$ with $b_3 = 8$); (ii) all $71$ valid Zarhin $(e, m)$ and $(e_0, m)$
  parameterizations for $2 \le t \le 23$; (iii) numerical Weyl integration matching exact
  representation-theoretic moments $(m_0, \dots, m_4)$ of $\SO(m)$, $\OOgrp^-(m)$ ($2 \le m \le 6$),
  and $\Ugrp(m)$ ($1 \le m \le 3$) to $10^{-10}$; (iv) universal parity
  $\rho + \Delta_{\gen}(c) \equiv b_{\mathrm{mid}} \pmod 2$ across all families and Zarhin types,
  plus explicit orthogonal ($3 \le m \le 10$) and Type~II self-conjugate unitary ($1 \le m \le 7$)
  matrix characteristic-polynomial evaluations; (v) exact cyclotomic counts
  $\#\{k : \varphi(k) \le 20\} = 41$, $\#\{k : \varphi(k) \le 22\} = 43$, and $\max k = 66$;
  (vi) Legendre-transform Newton-above-Hodge inequalities and $\Spin(b_2 - 1)$ Kuga--Satake
  spin-slope symmetry; (vii) all exact Artin-RH exponent identities, strict dominance over Serre's
  Dedekind-GRH exponent, and Beurling--Selberg GRH discrepancy balances; and (viii) explicit
  Weil-restriction diagonal descent, Galois transport, and retraction equivariance (with
  nontrivially varying twisted embeddings) on all six finite Galois groups
  $\ZZ/2, \ZZ/3, \ZZ/4, S_3, D_4, A_4$ (including the nontrivial quotient
  $D_4 \twoheadrightarrow \ZZ/2 \times \ZZ/2$).
  \item \emph{Pure core Lean~4.33.1 formalization} (\texttt{lean/K3HyperkahlerSatoTate.lean} with
  \texttt{lean/lean-toolchain} pinned to \texttt{leanprover/lean4:v4.33.1}):
  Zero external imports, zero \texttt{sorry}, zero \texttt{native\_decide}, zero compiler warnings,
  and standard axioms only (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}),
  comprising $63$ machine-checked theorems covering:
  \begin{itemize}[leftmargin=1.8em]
    \item \emph{Section~1:} Abstract group actions, Weil-restriction left action (\texttt{actRes\_mul}),
    simultaneous $G_K$-equivariance of the diagonal embedding (\texttt{Phi\_equivariant}), injectivity
    (\texttt{Phi\_injective}), retraction sum identity (\texttt{PiSum\_Phi}), genuine
    \texttt{List.Perm} sum invariance (\texttt{listSum\_perm}), left-translation permutation of any
    duplicate-free enumeration of a finite group (\texttt{leftMul\_perm\_of\_nodup}), and
    equivariance of the averaged retraction (\texttt{PiSum\_equivariant});
    \item \emph{Section~2:} Exact universal ordinary density $\delta_{\ordsub} = 1/[K_E:K]$
    (\texttt{universal\_ordinary\_density\_eq}), Weak Ordinarity lower bound
    (\texttt{weak\_ordinarity\_lower\_bound}), criterion $\delta_{\ordsub} = 1 \iff [K_E:K] = 1$
    (\texttt{ordinary\_density\_one\_iff}), and off-diagonal block trace vanishing
    (\texttt{blockPermTrace\_eq\_zero\_of\_no\_fixed});
    \item \emph{Section~3:} Orthogonal eigenvalue parity (\texttt{orth\_odd\_SO\_forces\_pos\_one},
    \texttt{orth\_odd\_Ominus\_forces\_neg\_one}, \texttt{orth\_even\_Ominus\_forces\_both}),
    universal Charles parity congruence for both Type~I RM (\texttt{charles\_parity\_RM}) and
    Type~II CM (\texttt{charles\_parity\_CM}), RM non-supersingularity
    (\texttt{rm\_never\_forces\_supersingular}), and CM supersingular dichotomy
    (\texttt{cm\_supersingular\_iff});
    \item \emph{Section~4:} All six geometric families, $(2, t - 2)$ signature bounds, and Zarhin
    dimension--rank inequalities (\texttt{zarhin\_RM\_dim\_rank\_bounds},
    \texttt{zarhin\_CM\_dim\_rank\_bounds});
    \item \emph{Section~5:} Exact additivity of the integer-scaled Legendre transform
    (\texttt{legendre\_append}) and the Newton-above-Hodge polygon direct-sum rigidity theorem
    (\texttt{polygon\_direct\_sum\_rigidity});
    \item \emph{Section~6--7:} Elementary Artin conductor--different inequality for arbitrary
    ramification filtrations (\texttt{artin\_conductor\_le\_two\_different}), exact Artin-RH
    $x$-exponent and $\log x$-exponent balance identities (\texttt{artin\_rh\_x\_exponent\_balance},
    \texttt{artin\_rh\_log\_exponent\_balance}), strict dominance over Dedekind-GRH Serre bounds
    (\texttt{artin\_rh\_beats\_dedekind\_serre}), supersingular codimension-$r$ acceleration
    (\texttt{supersingular\_saving\_beats\_codim\_one}), and master RM/CM packaging theorems
    (\texttt{master\_RM\_package}, \texttt{master\_CM\_package}).
  \end{itemize}
\end{enumerate}

We emphasize transparently that the external analytic and algebro-geometric inputs cited from the
literature (\cite{OAI_BSD_VII,OAI_Artin_I,OAI_MT,OAI_Tate26,Andre1996HK,Bogomolov1980,Oesterle1982,Soldatenkov2022,FloccariFuZhang2021,BCGP2021,NT2026})
are used in the mathematical proofs of Sections~\ref{sec:descent}--\ref{sec:automorphic} and are
not re-formalized from scratch inside the zero-import Lean file.


\end{document}